\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{subcaption}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,positioning,arrows.meta,shapes.geometric,fit,backgrounds,decorations.pathreplacing}
\usepackage{pgfplots}
\usepgfplotslibrary{groupplots}
\pgfplotsset{compat=1.17}
\usepackage{hyperref}
\hypersetup{colorlinks=true, linkcolor=black, citecolor=black, urlcolor=blue}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\usepackage{etoolbox}
\AtBeginEnvironment{lemma}{\crefalias{theorem}{lemma}}
\AtBeginEnvironment{proposition}{\crefalias{theorem}{proposition}}
\AtBeginEnvironment{corollary}{\crefalias{theorem}{corollary}}
\AtBeginEnvironment{definition}{\crefalias{theorem}{definition}}
\AtBeginEnvironment{remark}{\crefalias{theorem}{remark}}

\newcommand{\per}{\operatorname{per}}
\renewcommand{\deg}{\operatorname{deg}}
\newcommand{\bell}{\ell}
\newcommand{\Fs}{F^{\ast}}
\newcommand{\lean}[1]{\texttt{#1}}

\definecolor{afive}{HTML}{8A2F45}
\definecolor{afour}{HTML}{0F6F7F}
\definecolor{asix}{HTML}{B86E00}
\definecolor{soft}{HTML}{F1DFE4}
\definecolor{coolsoft}{HTML}{D9ECEF}
\definecolor{leanbg}{HTML}{F4F2EC}

\newenvironment{inlean}{\par\medskip\noindent\begin{tikzpicture}\node[fill=leanbg,rounded corners=2pt,
  inner sep=6pt,text width=\dimexpr\linewidth-12pt\relax,font=\small]\bgroup\textbf{In Lean.}\ }%
  {\egroup;\end{tikzpicture}\par\medskip}

\tikzset{
  v/.style={circle,fill=black,inner sep=1.3pt},
  cen/.style={circle,draw=black,fill=white,inner sep=2.2pt},
  box/.style={draw,rounded corners=2pt,align=center,font=\small,inner sep=4pt},
}

\title{The maximum Laplacian ratio of a tree:\\
a complete answer to a question of Brualdi and Goldwasser,\\
kernel-checked in Lean}
\author{Peter W.\ Murphy, MD}
\date{9 October 2026 \quad (preprint, not yet refereed)}

\begin{document}
\maketitle

\begin{abstract}
For a tree $T$ with Laplacian $L(T)$, Brualdi and Goldwasser (1984) introduced the
\emph{Laplacian ratio} $\pi(T)=\per L(T)/\prod_v\deg v$ and asked which tree on $n$ vertices
maximizes it. We answer the question for every $n$. For every $n\ge 4$ the maximum is attained by a
\emph{spider of cherry arms}: a centre carrying pendant paths of length two (cherries) and
\emph{arms}, an arm being a vertex that carries cherries. For $n\ge 492$ the centre carries only arms,
almost all with five cherries, and the exceptional arms are fixed by $6(n-1)\bmod 11$ through an explicit
rule; for $4\le n\le 491$ the maximizer is given by an explicit table. Along the way we determine the
exact exponential growth rate of the maximum,
$\tfrac{64}{621}\rho^{n}\le\max_{|T|=n}\pi(T)\le 2\rho^{n-1}$ with $\rho=(621/64)^{1/11}$, and prove the
sharp inequality behind it: every pendant subtree $b$ has matching weight at most $\rho^{|b|}$, with
equality exactly for the five-cherry arm. The whole argument is formalized in Lean~4 with Mathlib and
checked by the Lean kernel, depending only on Lean's three standard axioms. Large parts of it are
certificates: exact data produced by untrusted generators and checked by the kernel. We explain the
mathematics, show where each piece lives in the formal development and why it is organized that way,
and discuss what the answer and the method suggest.
\end{abstract}

\tableofcontents
\bigskip

\section{Introduction}

\subsection{The question}

Let $T$ be a tree on $n\ge2$ vertices, $D$ its diagonal degree matrix, $A$ its adjacency matrix and
$L(T)=D-A$ its Laplacian. Determinants and spectra of Laplacians are classical (see
Merris's survey~\cite{Merris1994}): by the matrix-tree theorem the principal minors count spanning trees. Permanents are a different matter. The permanent
$\per M=\sum_{\sigma}\prod_iM_{i,\sigma(i)}$ looks like the determinant without the signs, but it is
\#P-hard to compute in general~\cite{Valiant1979}, and there is no comparable structure theory.

Brualdi and Goldwasser~\cite{BG1984} studied $\per L(T)$ for trees and bipartite graphs. Since the
permanent of a Laplacian grows with the degrees, they normalized it and introduced the
\emph{Laplacian ratio}
\[
  \pi(T)=\frac{\per L(T)}{\prod_{v\in V(T)}\deg v}.
\]
They showed that $\pi(T)\ge 2$ for every tree on at least two vertices, with equality exactly for the
star, and they asked the natural companion question: \emph{which tree on $n$ vertices maximizes $\pi$?}

\subsection{A short history}

\paragraph{1984: the question.} Merris, Rebman and Watkins~\cite{MRW1981} had introduced the
permanental polynomial of the Laplacian a few years earlier; Brualdi and Goldwasser~\cite{BG1984} then
studied $\per L$ of trees and bipartite graphs systematically, giving bounds in terms of the number of
vertices, the degree sequence, the diameter and the matching number. Among much else, they showed that over trees on $n$ vertices the permanent
$\per L(T)$ itself is smallest for the star and largest for the path, so the permanent alone is not
interesting to optimize: it mostly rewards long paths with many vertices of degree two. Dividing by
$\prod_v\deg v$ removes that trivial effect, and they introduced the ratio $\pi(T)$ for exactly this
purpose. They proved the lower bound $\pi\ge2$ and posed extremal problems for the ratio, including
bounds for trees with a given bipartition and the maximum over all trees on $n$ vertices. Later work
sharpened the permanental bounds themselves; for instance, Geng, Hu and Li~\cite{GHL2010} determined the
minimal permanents of Laplacians of trees, also under a maximum-degree constraint.

\paragraph{2024--2025: the minimum side, and a conjecture for the maximum.} The minimum-type questions
were resolved first. Wu, Dong, Lai and Zeng~\cite{Wu2024} determined the minimum of $\pi$ over trees on $n$ vertices with
diameter at least $k$, and Wu, Dong and Lai~\cite{WDL2025} the minimum over trees with a given
bipartition. For the maximum, Wu, Dong and Lai made a precise conjecture. For odd $n$ the maximizer should
be the subdivided star with $(n-1)/2$ legs of length two, that is, a centre carrying only cherries,
$C^{(n-1)/2}$ in the notation below, with value
\[
  \pi\big(C^{(n-1)/2}\big)=2\Big(\frac32\Big)^{(n-3)/2};
\]
for even $n$ they conjectured explicit subdivided stars with closed-form values in the two classes
$n\equiv0$ and $n\equiv2\pmod4$. The conjecture is natural: cherries are the best small building block
(a cherry has matching weight $\tfrac32$ on two vertices), and for small $n$ it is correct.

\paragraph{2026: counterexamples.} Pant~\cite{Pant2026} refuted the conjecture. His trees are
caterpillars $T(a_1,\dots,a_m)$: a path $x_1x_2\cdots x_m$ in which $x_i$ carries $a_i$ cherries. He gave
three infinite families, $A_t=T(3,t,3)$ on $2t+15$ vertices, $B_t=T(t,t,t,t)$ on $8t+4$ vertices and
$C_t=T(t,t,t+1,t)$ on $8t+6$ vertices, whose ratios exceed the conjectured values from $t=4$ on, that is
from $n=23$, $36$ and $38$ respectively, one family for each residue class of the conjecture. He also
observed that the equality statement already fails at $n=21$, where $T(3,3,3)$ attains the conjectured
value with a different degree sequence. He concluded that determining the maximum remains open, and he
proposed no replacement.

\paragraph{How the pieces fit.} With the complete answer in hand (\cref{thm:main}), the earlier work
lines up exactly, which we find a pleasing check on everything involved:
\begin{itemize}
\item The Wu--Dong--Lai formulas give the true maximum for every $n\le22$, and for every even $n\le34$.
  They first fail at $n=23$, $36$ and $38$, precisely the sizes of Pant's first counterexamples $A_4$,
  $B_4$ and $C_4$.
\item At $n=21$ exactly two trees are maximal: the conjectured $C^{10}$ and Pant's $T(3,3,3)$. Rooted at
  its middle vertex, $T(3,3,3)$ is the spider $C^3A_3^2$ (three cherries and two arms with three cherries
  each), and the two values agree: both equal $19683/256$.
\item At $n=23$ Pant's $A_4=T(3,4,3)$ is \emph{the} maximizer: rooted at its middle vertex it is the
  spider $C^4A_3^2$. His other two families are caterpillars with four hubs, which are never spiders, so by
  \cref{thm:reduction} they are never maximal; at $n=36$ and $38$ the maximizers are $C^4A_4^3$ and
  $C^5A_4^3$.
\end{itemize}
So the answer grows out of both earlier proposals. Wu, Dong and Lai were right that pendant paths of
length two are the basic unit; Pant was right that grouping them on several hubs beats a single hub of
cherries. What neither family captures is the eventual structure: one hub carrying \emph{arms}, each a
second-level hub with exactly five cherries.

\subsection{The answer}

This paper answers the question for every $n$. The answer is built from two small pieces (\cref{fig:spider}).

\begin{definition}[cherries, arms, spiders]
A \emph{cherry} is a pendant path of length two. For $j\ge1$ an \emph{arm} $A_j$ is a vertex, adjacent
to the centre, that carries $j$ cherries and nothing else; it has $2j+1$ vertices. We write $A_0$ for
a leaf adjacent to the centre. A \emph{spider of cherry arms} (in this paper, simply a \emph{spider})
is a tree with a vertex, the \emph{centre}, all of whose branches are leaves, cherries or arms. We write
$C^{c}A_{j_1}A_{j_2}\cdots$ for the spider whose centre carries $c$ cherries and arms
$A_{j_1},A_{j_2},\dots$, and use exponents for repeated arms.
\end{definition}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=0.8]
  \node[cen] (o) at (0,0) {};
  \foreach \a/\ang in {1/90,2/210,3/330} {
    \node[v,afive] (a\a) at (\ang:1.6) {};
    \draw (o)--(a\a);
    \foreach \k in {0,...,4} {
      \pgfmathsetmacro{\t}{\ang-48+24*\k}
      \node[v] (m\a\k) at ($(a\a)+(\t:0.9)$) {};
      \node[v] (l\a\k) at ($(a\a)+(\t:1.65)$) {};
      \draw (a\a)--(m\a\k)--(l\a\k);
    }
  }
\end{tikzpicture}
\qquad
\begin{tikzpicture}[scale=0.8]
  \node[v,afive] (a) at (0,0) {};
  \node[cen] (p) at (0,-1.3) {};
  \draw[dashed] (a)--(p);
  \foreach \k in {0,...,4} {
    \pgfmathsetmacro{\t}{30+30*\k}
    \node[v] (m\k) at (\t:0.9) {};
    \node[v] (l\k) at (\t:1.7) {};
    \draw (a)--(m\k)--(l\k);
  }
  \node at (0,-2.0) {\small $T=\tfrac{621}{64}=\rho^{11}$};
\end{tikzpicture}
\caption{Left: the spider $A_5^{3}$ on 34 vertices (centre drawn open). For large $n$ the maximizer
looks like this, a centre carrying many five-cherry arms; small sizes are more varied, and at $n=34$
itself the maximizer is $C^8A_8$. Right: the five-cherry arm $A_5$, an 11-vertex pendant subtree whose
matching weight is exactly $\rho^{11}$. It is the unique pendant subtree attaining the sharp bound of
\cref{thm:sharp}.}
\label{fig:spider}
\end{figure}

\begin{theorem}[main theorem]\label{thm:main}
For every $n\ge4$ the tree $\mathrm{bgMax}(n)$ below has $n$ vertices and maximizes $\pi$ over all trees
on $n$ vertices.
\begin{enumerate}
\item For $n\ge 492$, put $s=6(n-1)\bmod 11$. The centre of $\mathrm{bgMax}(n)$ carries only arms, and
  all of them are $A_5$ except:
  \begin{itemize}
  \item $s\in\{1,2,3,4\}$: $s$ arms are $A_6$; except that for $s=3$ with $n\le722$ and for $s=4$ with
    $n\le 2319$, instead $11-s$ arms are $A_4$;
  \item $s\in\{5,\dots,10\}$: $11-s$ arms are $A_4$.
  \end{itemize}
\item For $4\le n\le 491$, $\mathrm{bgMax}(n)$ is the spider listed in \cref{app:table}.
\end{enumerate}
For $n\le3$ there is only one tree on $n$ vertices.
\end{theorem}

The recipe is easier to remember than it looks. An $A_5$ has 11 vertices, an $A_4$ has 9 and an $A_6$
has 13. After the centre there are $n-1$ vertices to distribute, and $n-1\equiv2s\pmod{11}$. Each $A_6$
used in place of an $A_5$ adds $2$ modulo 11 and each $A_4$ subtracts $2$, so $s$ copies of $A_6$, or
$11-s$ copies of $A_4$, exactly absorb the remainder (\cref{tab:rule}). The theorem says which of the two
ways wins. The two late switches at $n=722$ and $n=2319$ are genuine: they are where two very close
competitors trade places (\cref{fig:race}).

\begin{table}[h]\centering\small
\begin{tabular}{@{}l|ccccccccccc@{}}
\toprule
$s=6(n-1)\bmod 11$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
\midrule
non-$A_5$ arms & none & $A_6$ & $A_6^2$ & $A_6^3$ & $A_6^4$ & $A_4^6$ & $A_4^5$ & $A_4^4$ & $A_4^3$ & $A_4^2$ & $A_4$\\
until the switch & & & & $A_4^8$ & $A_4^7$ & & & & & & \\
 & & & & \scriptsize($n\le722$) & \scriptsize($n\le2319$) & & & & & & \\
\bottomrule
\end{tabular}
\caption{The rule of \cref{thm:main} for $n\ge492$, class by class. All other arms are $A_5$, and the
centre carries no cherries or leaves.}
\label{tab:rule}
\end{table}

\paragraph{Why five cherries.} The number $\rho=(621/64)^{1/11}\approx1.22948$ is the exact exponential
growth rate of the maximum.

\begin{theorem}[growth rate]\label{thm:growth}
For every $n\ge1$,
$\displaystyle \frac{64}{621}\,\rho^{n}\ \le\ \max_{|T|=n}\pi(T)\ \le\ 2\,\rho^{\,n-1}.$
\end{theorem}

The upper bound comes from a sharp inequality for pendant subtrees (\cref{thm:sharp}): every pendant
subtree $b$ contributes a factor at most $\rho^{|b|}$, with equality only for the five-cherry arm. So
each vertex of a tree can contribute at most a factor $\rho$ to $\pi$, and only vertices inside
five-cherry arms achieve it. A maximizer therefore uses as many five-cherry arms as the arithmetic of $n$
allows, and all the difficulty is in the lower-order terms. For comparison, Pant's families grow like
$(3/2)^{n/2}\approx1.2247^{n}$, just below $\rho$.

\subsection{How the proof goes}

The proof has three layers.

\begin{enumerate}[label=(\alph*)]
\item \emph{Algebra.} For a tree, the permanent of the Laplacian is a weighted count of matchings, and
  a cavity recursion computes it from the leaves up (\cref{sec:matching,sec:cavity}).
\item \emph{Reduction to spiders.} Rooting a tree at a vertex of maximum degree, we show that any tree
  which is not a spider is strictly beaten by some spider with the same number of vertices
  (\cref{sec:reduction}). The engine is the sharp inequality of \cref{sec:ceiling}, refined into per-vertex
  inequalities that measure how much each non-spider feature costs.
\item \emph{Optimization over spiders.} Spiders form an explicit family with a closed-form value. We
  solve the optimization over it exactly (\cref{sec:spiders}).
\end{enumerate}

Each layer is split by size, because different arguments are efficient in different ranges
(\cref{fig:map}):

\begin{center}\small
\begin{tabular}{@{}lp{0.42\textwidth}p{0.33\textwidth}@{}}
\toprule
$n$ & reduction to spiders & best spider \\
\midrule
$4$--$6$ & \multicolumn{2}{p{0.78\textwidth}}{exact rational evaluation of every tree} \\
$7$--$149$ & envelope certificate (degree $\le 23$) + high-degree theorem & table sweep \\
$150$--$491$ & credited rate cells + high-degree theorem & table sweep \\
$\ge 492$ & rate cells + high-degree theorem & exchange lemmas + 223 polynomial certificates \\
\bottomrule
\end{tabular}
\end{center}

\subsection{How to read this paper}

The mathematics is presented in the usual way, with proofs or proof outlines. Alongside it, shaded
paragraphs marked \textbf{In Lean} say where each step lives in the formal development, what the formal
statement is, and why it is organized the way it is. A reader interested only in the mathematics can
skip them. A reader who wants to audit the formal proof should read them together with
\cref{sec:lean}, which spells out exactly what the Lean theorem says, and with the reading guide
\texttt{formalization/READING\_GUIDE.md} in the repository.

\paragraph{Status.} Every step is formalized in Lean~4~\cite{Lean4} with Mathlib~\cite{Mathlib} and checked by the
Lean kernel. The headline theorems depend only on \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}, with no \lean{sorry}, no \lean{native\_decide} and no added axioms. The result has not
yet been refereed. The kernel certifies the deductions. What a reader must still check is that the formal
statement says what we claim it says, and \cref{sec:lean} is written to make that check easy. The work
was carried out with extensive help from an AI system (see the acknowledgements). Partly for that reason
we have tried to make every claim checkable by machine and every certificate reproducible from scratch.

\begin{figure}[tbp]\centering
\begin{tikzpicture}[font=\small,
  stage/.style={box,fill=coolsoft,text width=27mm},
  lean/.style={font=\scriptsize\ttfamily,text=black!60,align=center},
  arr/.style={-{Stealth[length=2mm]}}]
  \node[box,fill=soft,text width=70mm] (all) at (0,0) {every tree $T$ on $n$ vertices};
  \node[box,text width=70mm] (root) at (0,-1.1) {reroot at a vertex of maximum degree $k$};
  \node[stage] (hi) at (-5.4,-2.9) {$k\ge24$\\ tangent envelope:\\ non-atoms lose $\ge\frac1{75}$};
  \node[stage] (e)  at (-1.8,-2.9) {$k\le23$\\ $7\le n\le149$\\ envelope certificate};
  \node[stage] (m)  at ( 1.8,-2.9) {$k\le23$\\ $150\le n\le491$\\ credited rate cells};
  \node[stage] (r)  at ( 5.4,-2.9) {$k\le23$\\ $n\ge492$\\ linear deficit};
  \node[lean,anchor=north] (lhi) at (hi.south) {BGSpiderReduction\\BGSpiderCells\\BGHighDegreeSmall};
  \node[lean,anchor=north] (le) at (e.south) {BGEnvCert/*\\(57 G149 shards)};
  \node[lean,anchor=north] (lm) at (m.south) {BGSpiderMid*};
  \node[lean,anchor=north] (lr) at (r.south) {BGSpiderLowDegree};
  \node[box,fill=soft,text width=70mm] (sp) at (0,-5.7) {every maximizer is a spider (\cref{thm:reduction})};
  \node[stage,text width=40mm] (tab) at (-2.6,-7.2) {$n\le491$: kernel sweep of\\ every balanced spider};
  \node[stage,text width=46mm] (rule) at (2.9,-7.2) {$n\ge492$: structure +\\ 223 polynomial certificates};
  \node[lean,anchor=north] at (tab.south) {BGSpiderTable*};
  \node[lean,anchor=north] at (rule.south) {BGSpiderStruct, BGSpiderCand*};
  \node[stage,text width=20mm] (tiny) at (-6.2,-7.2) {$4\le n\le6$\\ every tree\\ evaluated};
  \node[lean,anchor=north] at (tiny.south) {BGMaximizerTiny};
  \node[box,fill=soft,text width=70mm] (ans) at (0,-9.4) {$\mathrm{bgMax}(n)$ maximizes $\pi$ for every $n\ge4$};
  \node[lean,anchor=north] at (ans.south) {BGMaximizerAll.bg\_maximizer\_all};
  \draw[arr] (all)--(root);
  \foreach \x in {hi,e,m,r} {\draw[arr] (root.south) -- (\x.north);}
  \foreach \x in {lhi,le,lm,lr} {\draw[arr] (\x.south) -- (sp.north);}
  \draw[arr] (sp)--(tab); \draw[arr] (sp)--(rule);
  \draw[arr] ($(tab.south)+(0,-0.4)$) -- (ans.north);
  \draw[arr] ($(rule.south)+(0,-0.4)$) -- (ans.north);
  \draw[arr] ($(tiny.south)+(0,-0.4)$) |- (ans.west);
\end{tikzpicture}
\caption{The proof at a glance, with the Lean modules that carry each step. The top half shows that every
maximizer is a spider, the bottom half finds the best spider, and \lean{BGMaximizerAll} joins the ranges.}
\label{fig:map}
\end{figure}

\section{From permanents to matchings}\label{sec:matching}

The first step is classical, and it is what makes the problem tractable at all: for a tree, the
permanent of the Laplacian collapses to a sum over matchings.

\begin{theorem}[\cite{BG1984,Pant2026}]\label{thm:matchsum}
For a tree $T$,
\[
  \per L(T)=\sum_{M}\ \prod_{v\notin V(M)}\deg v,
  \qquad\text{hence}\qquad
  \pi(T)=\sum_{M}\ \prod_{uv\in M}\frac{1}{\deg u\,\deg v},
\]
the sums running over all matchings $M$ of $T$, including the empty one, and $V(M)$ denoting the set of
matched vertices.
\end{theorem}
\begin{proof}
A term $\prod_i L_{i,\sigma(i)}$ of the permanent is nonzero only if every $i$ is fixed by $\sigma$ or
sent to a neighbour. The non-trivial cycles of $\sigma$ then run along edges of $T$. Since $T$ has no
cycles, they are transpositions along edges, that is, a matching $M$. A fixed point contributes
$L_{ii}=\deg i$ and a matched edge contributes $L_{ij}L_{ji}=(-1)(-1)=1$. Dividing by $\prod_v\deg v$
gives the second formula.
\end{proof}

So $\pi(T)$ is a \emph{weighted matching count}: every matching contributes the product, over its edges,
of $1/(\deg u\deg v)$. The empty matching contributes $1$; single edges contribute a little each; larger
matchings contribute products of these small numbers (\cref{fig:matching}). In statistical-physics
language, $\pi$ is the partition function of a monomer-dimer system in the sense of Heilmann and
Lieb~\cite{HL1972}, with a dimer on edge $uv$ carrying activity $1/(\deg u\deg v)$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.0]
  \node[cen,label=below:{\scriptsize 3}] (c) at (0,0) {};
  \node[v,label=below:{\scriptsize 2}] (a1) at (-1.3,0) {};
  \node[v,label=below:{\scriptsize 1}] (a2) at (-2.6,0) {};
  \node[v,label=below:{\scriptsize 2}] (b1) at (1.3,0) {};
  \node[v,label=below:{\scriptsize 1}] (b2) at (2.6,0) {};
  \node[v,label=right:{\scriptsize 1}] (l) at (0,1.2) {};
  \draw (a2)--(a1)--(c)--(b1)--(b2); \draw (c)--(l);
  \draw[line width=2.4pt,afive,opacity=0.75] (a2)--(a1);
  \draw[line width=2.4pt,afive,opacity=0.75] (c)--(l);
  \draw[line width=2.4pt,afive,opacity=0.75] (b1)--(b2);
  \node[align=left,font=\small,anchor=west] at (3.3,0.4)
   {weight of this matching\\ $=\dfrac{1}{1\cdot2}\cdot\dfrac{1}{3\cdot1}\cdot\dfrac{1}{2\cdot1}=\dfrac1{12}$};
  \node[align=left,font=\small,anchor=west] at (3.3,-1.0)
   {$\pi(T)=\sum_M(\text{weight of }M)=\dfrac{7}{2}$};
\end{tikzpicture}
\caption{The spider $C^2A_0$ on six vertices (centre open, degrees shown by each vertex) and one of its
matchings. Each matched edge $uv$ contributes $1/(\deg u\deg v)$. Summing over all 12 matchings,
including the empty one, gives $\pi(T)=\per L(T)/\prod\deg v=7/2$.}
\label{fig:matching}
\end{figure}

Two consequences are worth drawing out. First, $\per L(T)$ is not hard to compute for trees:
\cref{thm:matchsum} and the recursion of the next section compute it in linear time. Every value in this
paper is an exact rational that anyone can recompute. Second, the maximization problem now has a clear
tension. A matched edge is worth more when its endpoints have small degree, but small degrees mean few
edges, and every edge incident to a vertex raises that vertex's degree and so lowers the weight of all
its other edges. The maximizer resolves this tension in a surprisingly rigid way.

\begin{inlean}
This is \lean{pi\_eq\_msum} in \lean{Matching.lean}, proved for any finite acyclic simple graph with
Mathlib's \lean{Matrix.permanent}. It is the only place where the permanent enters the formal proof.
Everything afterwards works with the matching sum, called \lean{Aobj}, and the bridge theorem
\lean{pi\_utree} in \lean{R47Tree.lean} says that for the trees of the formalization \lean{Aobj t}
equals $\per L/\prod\deg$ of the realized graph. That is how the final theorem can be stated literally
for the permanent (\cref{sec:lean}).
\end{inlean}

\section{The cavity recursion}\label{sec:cavity}

Matching sums on trees can be computed from the leaves upward. This is the ``cavity method'' of
statistical physics (see, e.g., Mézard and Montanari~\cite{MM2009}); on a tree it is exact, and it is the
workhorse of the whole proof.

\paragraph{Planted branches.} A \emph{planted branch} $b$ is a rooted tree whose root will be attached to
one further vertex, its parent. Degrees are always measured in the final tree, so the root of $b$ has
degree $d_b=(\text{number of children})+1$. Let $T_b$ be the matching sum of \cref{thm:matchsum}
restricted to edges of $b$, and $T^{\circ}_b$ the same sum over matchings that leave the root of $b$
unmatched. The ratio
\[
  y_b=\frac{T^{\circ}_b}{d_b\,T_b}
\]
is the \emph{message} that $b$ sends to its parent: it measures how available the root of $b$ is to be
matched upward, per unit of its degree. Splitting the matchings of $b$ according to whether, and to
which child, the root is matched gives the recursion
\begin{equation}\label{eq:cavity}
  T_b=\Big(\prod_{c}T_c\Big)\frac{d_b+R_b}{d_b},\qquad
  y_b=\frac{1}{d_b+R_b},\qquad R_b=\sum_c y_c,
\end{equation}
where the products and sums run over the children $c$ of the root (\cref{fig:cavity}). Indeed
$T^{\circ}_b=\prod_cT_c$, and matching the root to child $c$ contributes
$\frac{1}{d_bd_c}T^{\circ}_c\prod_{c'\neq c}T_{c'}=\frac{y_c}{d_b}\prod_{c'}T_{c'}$. A leaf has $T=1$
and $y=1$. For a tree rooted at a vertex with $k$ children, the same computation with $d=k$ (the root has
no parent) gives
\begin{equation}\label{eq:root}
  \pi(T)=\Big(\prod_{c}T_c\Big)\Big(1+\frac{R}{k}\Big),\qquad R=\sum_c y_c .
\end{equation}
Since \eqref{eq:cavity} multiplies in one factor per vertex, a useful rewriting is
\begin{equation}\label{eq:logsum}
  \log T_b=\sum_{v\in b}\log\Big(1+\frac{R_v}{d_v}\Big).
\end{equation}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1]
  \node[v,label=left:{\small $v$}] (v) at (0,0) {};
  \node[cen] (p) at (0,1.2) {};
  \node[font=\small,anchor=west] at (0.2,1.2) {parent};
  \draw[dashed] (v)--(p);
  \foreach \x/\lab in {-2.4/1,-0.8/2,2.4/k} {
    \coordinate (c\lab) at (\x,-1.3);
    \draw (v)--(c\lab);
    \draw[fill=coolsoft] (c\lab)--++(-0.6,-1.2)--++(1.2,0)--cycle;
    \node[v] at (c\lab) {};
    \node[font=\scriptsize] at ($(c\lab)+(0,-1.5)$) {$(T_{c_\lab},\,y_{c_\lab})$};
  }
  \node at (0.8,-1.9) {$\cdots$};
  \draw[-{Stealth},afive,thick] (3.6,-1.8)--(3.6,0.2);
  \node[align=left,font=\small,anchor=west] at (3.8,-0.8)
    {$T_v=\prod_c T_c\cdot\dfrac{d_v+R_v}{d_v}$\\[4pt] $y_v=\dfrac{1}{d_v+R_v}$\\[4pt] $R_v=\sum_c y_c,\quad d_v=k+1$};
\end{tikzpicture}
\caption{The cavity recursion. Each child subtree summarizes itself by a weight $T$ and a message $y$,
and the vertex combines them. The whole tree's ratio is the same combination at the root, with $d=k$
because the root has no parent.}
\label{fig:cavity}
\end{figure}

\paragraph{Atoms.} Iterating \eqref{eq:cavity} on the smallest pieces:
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
piece & vertices & weight $T$ & message $y$\\
\midrule
leaf $A_0$ & 1 & $1$ & $1$\\
cherry & 2 & $3/2$ & $1/3$\\
arm $A_j$ & $2j+1$ & $(3/2)^j\,\frac{4j+3}{3(j+1)}$ & $\frac{3}{4j+3}$\\
\bottomrule
\end{tabular}
\end{center}
For the arm, the arm vertex has degree $j+1$ and receives $R=j/3$ from its $j$ cherries. In particular
\[
  T(A_5)=\Big(\frac32\Big)^5\cdot\frac{23}{18}=\frac{243}{32}\cdot\frac{23}{18}=\frac{621}{64},
\]
and the arithmetic identity $27\cdot23=621$ hidden in this line will reappear as the reason the extremal
structure is exactly tight.

Which piece gives the most weight per vertex? \Cref{fig:rates} plots $\log T(A_j)/(2j+1)$. A cherry
gives $\tfrac12\log\tfrac32\approx0.2027$ per vertex. Arms do better, and the best is $A_5$, at
$0.2065862$, with $A_4$ ($0.2064721$) and $A_6$ ($0.2064696$) just behind. As $j$ grows the arm
approaches the cherry value, because the arm vertex itself becomes a negligible fraction of the arm.
This small plot already contains the answer's shape: use $A_5$'s wherever possible, and fix the
remainder with the nearly-as-good $A_4$ and $A_6$. What the plot does \emph{not} show, and what makes
the problem hard, is that the root factor $1+R/k$ in \eqref{eq:root} also depends on the messages: arms
with larger $y$ (smaller arms) help the root. The rule in \cref{thm:main} is the outcome of that
competition.

\begin{figure}[htbp]\centering
\begin{tikzpicture}
\begin{axis}[width=0.78\textwidth,height=5.4cm,xlabel={$j$ (cherries on the arm)},
  ylabel={$\log T(A_j)/(2j+1)$},xmin=0.5,xmax=15.5,ymin=0.185,ymax=0.2095,
  xtick={1,...,15},yticklabel style={/pgf/number format/fixed,/pgf/number format/precision=3},
  grid=major,grid style={black!10},tick label style={font=\scriptsize},label style={font=\small}]
  \addplot[mark=*,mark size=1.6pt,afour,thick] table[x=j,y=rate] {rates.dat};
  \addplot[dashed,black!60,domain=0.5:15.5] {0.2027326};
  \node[font=\scriptsize,anchor=north east] at (axis cs:15.3,0.2025) {cherry: $\tfrac12\log\tfrac32$};
  \addplot[dotted,afive,thick,domain=0.5:15.5] {0.2065862};
  \node[font=\scriptsize,afive,anchor=south] at (axis cs:5,0.2068) {$A_5$: $\log\rho$};
\end{axis}
\end{tikzpicture}
\caption{Weight per vertex of the arm $A_j$. The five-cherry arm is the unique maximum, and its value
$\log\rho$ is the growth rate of the maximum of $\pi$ (\cref{thm:growth}). The arms $A_4$ and $A_6$
trail it by about $10^{-4}$, and long arms tend to the cherry value.}
\label{fig:rates}
\end{figure}

\begin{inlean}
The formalization has two models of trees and a bridge between them. \lean{UTree} (file
\lean{R47Tree.lean}) is the ``real'' tree: a rooted tree that can be realized as a Mathlib
\lean{SimpleGraph}, which is where the permanent lives. \lean{BGSCL.Branch} is a lightweight copy
designed for recursion, and \lean{BGSCL.cav} computes the pair $(T^{\circ}_b,T_b)$ by
\eqref{eq:cavity}; \lean{bY} is the message and \lean{piRoot} is \eqref{eq:root}. The translation
\lean{fromU} from \lean{UTree} to \lean{Branch} and the theorem \lean{Aobj\_eq\_piRoot} (file
\lean{BGMaximizer.lean}) say that computing with the lightweight model gives the true matching sum. Why
two models? Proofs about permanents need a graph with a vertex type; proofs by recursion and by kernel
computation need a plain inductive type with no graph attached. Keeping them separate, and proving once
that they agree, keeps both kinds of proof simple.
\end{inlean}

\section{The sharp ceiling and the growth rate}\label{sec:ceiling}

Write $\Fs=\tfrac1{11}\log\tfrac{621}{64}=\log\rho$ and, for a planted branch $b$ with $|b|$ vertices,
\[
  \bell(b)=\log T_b-|b|\,\Fs .
\]
Think of $\bell(b)$ as the \emph{profit} of the branch: its log-weight minus the best possible
log-weight for its size. The central inequality says profit is never positive.

\begin{theorem}[sharp ceiling]\label{thm:sharp}
Every planted branch $b$ satisfies $T_b\le\rho^{|b|}$, that is $\bell(b)\le0$, with equality if and only
if $b$ is the five-cherry arm $A_5$.
\end{theorem}

\subsection{Subactions: paying for a vertex with its children's credit}

By \eqref{eq:logsum}, the profit is a sum of local terms,
\[
  \bell(b)=\sum_{v\in b}e_v,\qquad e_v=\log\Big(1+\frac{R_v}{d_v}\Big)-\Fs .
\]
Some vertices have $e_v>0$ (a vertex whose children send it large messages does well locally) and some
have $e_v<0$ (a leaf has $e=-\Fs$). A term-by-term bound is hopeless. Instead we look for a
\emph{potential} $\varrho\ge0$ on vertices, depending only on a vertex's local state, such that
\begin{equation}\label{eq:sub}
  e_v+\varrho(v)\ \le\ \sum_{c\text{ child of }v}\varrho(c)\qquad\text{for every vertex }v.
\end{equation}
Read \eqref{eq:sub} as a budget: each vertex may run a local profit $e_v$, but must pay for it out of
the credit $\varrho(c)$ banked by its children, and must also bank credit $\varrho(v)$ for its own
parent. Summing \eqref{eq:sub} over all vertices of $b$, each $\varrho(v)$ appears once on the left and
once on the right (at its parent), except the root's, so everything telescopes (\cref{fig:telescope}):
\[
  \bell(b)=\sum_ve_v\ \le\ -\varrho(\mathrm{root})\ \le\ 0 .
\]
In the language of ergodic optimization such a $\varrho$ is a \emph{subaction}~\cite{Bousch2001,Jenkinson2019}; its
existence is the discrete analogue of finding a calibrating potential for an optimal orbit.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.0,
  lab/.style={font=\scriptsize,fill=white,inner sep=1pt}]
  \node[v] (r) at (0,0) {};
  \node[v] (a) at (-2.8,-1.5) {}; \node[v] (b) at (0,-1.5) {}; \node[v] (c) at (2.8,-1.5) {};
  \node[v] (a1) at (-3.8,-3.0) {}; \node[v] (a2) at (-1.8,-3.0) {};
  \node[v] (c1) at (2.8,-3.0) {};
  \draw (r)--(a) (r)--(b) (r)--(c) (a)--(a1) (a)--(a2) (c)--(c1);
  \node[lab,anchor=south] at (r.north) {$e_r+\varrho(r)\le\varrho(a)+\varrho(b)+\varrho(c)$};
  \node[lab,anchor=south east] at (a.north west) {$e_a+\varrho(a)\le\varrho(a_1)+\varrho(a_2)$};
  \node[lab,anchor=south west] at (c.north east) {$e_c+\varrho(c)\le\varrho(c_1)$};
  \node[lab,anchor=north] at (a1.south) {$e_{a_1}+\varrho(a_1)\le0$};
  \node[lab,anchor=north] at (a2.south) {$e_{a_2}+\varrho(a_2)\le0$};
  \node[lab,anchor=north] at (b.south) {$e_{b}+\varrho(b)\le0$};
  \node[lab,anchor=north] at (c1.south) {$e_{c_1}+\varrho(c_1)\le0$};
  \node[font=\small,align=center] at (0,-4.2)
    {add them up: every $\varrho$ except the root's cancels, so $\sum_ve_v\le-\varrho(r)\le0$};
\end{tikzpicture}
\caption{Why a subaction proves the ceiling. Each vertex's inequality pays its local profit $e_v$ out
of its children's credit; summed over the tree, the credits cancel along every edge.}
\label{fig:telescope}
\end{figure}

\paragraph{The witness.} Remarkably, a very simple potential works. Writing $y$ for a vertex's message
and grouping vertices by their number of children,
\[
  \varrho_{\mathrm{wit}}=
  \begin{cases}
    \Fs & \text{leaf},\\[1pt]
    2\Fs-\log\tfrac32+\tfrac14\big(y-\tfrac13\big) & \text{one child},\\[1pt]
    \tfrac1{32}\,y & \text{two children},\\[1pt]
    \tfrac1{384}\,y & \text{three children},\\[1pt]
    0 & \text{four or more children}.
  \end{cases}
\]
Three instances of \eqref{eq:sub} are equalities, and they are exactly the three kinds of vertex in
$A_5$:
\begin{itemize}
\item a leaf: $e=-\Fs$ and $\varrho=\Fs$, so $e+\varrho=0$;
\item the middle vertex of a cherry (one leaf child, message $1/3$):
  $e+\varrho=(\log\tfrac32-\Fs)+(2\Fs-\log\tfrac32)=\Fs=\varrho(\text{leaf})$;
\item the arm vertex with five cherries ($d=6$, $R=5/3$, $\varrho=0$):
  $e=\log\tfrac{23}{18}-\Fs$, and the children's credit is $5(2\Fs-\log\tfrac32)$. These agree exactly
  when $11\Fs=\log\big(\tfrac{23}{18}(\tfrac32)^5\big)=\log\tfrac{621}{64}$, which is the definition of
  $\Fs$.
\end{itemize}
Every other instance of \eqref{eq:sub} holds with room to spare. Checking that is a finite computation
once one notices that \eqref{eq:sub} only involves a vertex and its children's local states. Large
degrees need no case split: a vertex with four or more children carries no credit itself, and a single
tangent-line bound on $\log(1+R/d)$ settles all of them at once. The verification splits into cells by degree and by ranges of the children's messages;
in each cell the inequality compares a rational envelope against a rational enclosure of a logarithm.

\paragraph{Equality.} If $\bell(b)=0$ then every inequality along $b$ is tight. Tightness at the root
forces degree six, and at degree six it forces all five children to be cherries: a single non-cherry
child makes the cell strict. The strictness needs the numerical fact $2\Fs-\log\tfrac32<\tfrac1{96}$,
which follows from $\log x<x-1$ at $x=(621/64)^2(2/3)^{11}\neq1$. (The strict form is needed because the
formal proof relaxes the message bound $y<\frac13$ of a vertex with two children to $y\le\frac13$; even
with the strict bound the non-strict form would be needed, since such messages come arbitrarily close to
$\frac13$.) At degree three the non-strict
version of this bound is exactly tight, so it cannot be weakened.

\begin{inlean}
The subaction bridge (\lean{ceiling\_of\_witness}) and \lean{$\rho$wit} are in \lean{BGSCLSubaction.lean};
the cells are in \lean{BGSCLSubactionD4Cells.lean} (35 cells for vertices of degree four, which have three children),
\lean{BGSCLSubactionTailWrap.lean} (high degree) and the dispatcher \lean{BGSCLSubactionDispatch.lean},
which sorts a vertex's children and sends it to the right cell. The logarithm bounds are the tangent inequality
$\log x\le x-1$ and Taylor bounds for $\exp$ with explicit remainders, proved as ordinary Mathlib
lemmas, so no floating point is trusted. \lean{BGSCLSharp.bg\_sharp} packages both halves of \cref{thm:sharp}.
\end{inlean}

\subsection{The growth rate}

\begin{proof}[Proof of \cref{thm:growth}]
Root $T$ anywhere. In \eqref{eq:root} each child $c$ is a planted branch, so $\prod_cT_c\le\rho^{n-1}$
by \cref{thm:sharp}; and each $y_c\le1$, so $1+R/k\le2$. For the lower bound, take a centre
carrying $K=\lfloor (n-1)/11\rfloor$ arms $A_5$, and fill the remaining at most ten vertices with
cherries and at most one leaf; each has $T\ge1$, so $\pi\ge\rho^{11K}\ge\tfrac{64}{621}\rho^{n}$.
\end{proof}

\begin{inlean}
\lean{R3Cert.Step3.bg\_max\_growth} in \lean{BGGrowthRate.lean}. It is stated for \lean{UTree} and
\lean{Aobj}, so via \lean{pi\_utree} it is a statement about permanents.
\end{inlean}

\Cref{fig:ratio} shows $\pi(\mathrm{bgMax}(n))/\rho^{n-1}$ for $n\le1500$. After a transient it settles
into a band near $1.13$, with a period-11 wiggle that reflects the residue rule. The two bounds of
\cref{thm:growth} are far apart in constant but equal in rate; the whole remaining effort of the paper
is to determine the constant, and the tree, exactly.

\begin{figure}[htbp]\centering
\begin{tikzpicture}
\begin{axis}[width=0.92\textwidth,height=5.4cm,xlabel={$n$},ylabel={$\max\pi/\rho^{n-1}$},
  xmin=0,xmax=1500,ymin=1.11,ymax=1.36,grid=major,grid style={black!10},
  yticklabel style={/pgf/number format/fixed,/pgf/number format/precision=2},
  tick label style={font=\scriptsize},label style={font=\small},
  legend style={font=\scriptsize,at={(0.98,0.95)},anchor=north east}]
  \addplot[only marks,mark=*,mark size=0.45pt,afour] table[x=n,y=r] {ratio_table.dat};
  \addplot[only marks,mark=*,mark size=0.45pt,afive] table[x=n,y=r] {ratio_rule.dat};
  \legend{table ($n\le491$),rule ($n\ge492$)}
  \draw[dashed,black!50] (axis cs:492,1.11)--(axis cs:492,1.36);
\end{axis}
\end{tikzpicture}
\caption{The normalized maximum $\pi(\mathrm{bgMax}(n))/\rho^{n-1}$. \Cref{thm:growth} confines it to
$[\tfrac{64}{621}\rho,\,2]$; the true values lie between $1.12$ and $1.35$ and oscillate with period 11
for large $n$.}
\label{fig:ratio}
\end{figure}

\section{Every maximizer is a spider}\label{sec:reduction}

We now show that a tree that is not a spider cannot be a maximizer. The idea is to measure precisely
how much each departure from spider shape costs, and to show the cost always exceeds any possible gain.

\subsection{Setting up the comparison}

\paragraph{Rooting at maximum degree.} Rerooting a tree changes neither $\pi$ nor the vertex count, so
we may root at a vertex of maximum degree $k$. Then every vertex has at most $k-1$ children. For the low-degree
arguments below this cap is what makes finitely many local inequalities suffice; the high-degree argument
needs no cap. Call the root's children
$b_1,\dots,b_k$. The \emph{atoms} are the leaf, the cherry and the arms $A_j$; the tree is a spider
centred at the root exactly when every $b_i$ is an atom (\cref{fig:reduction}).

\paragraph{The profit identity.} Taking logarithms in \eqref{eq:root},
\begin{equation}\label{eq:lagrange}
  \log\pi-(n-1)\Fs=\sum_{i=1}^{k}\bell(b_i)+\log\Big(1+\frac{S}{k}\Big),\qquad S=\sum_i y_{b_i}.
\end{equation}
By \cref{thm:sharp} every term of the sum is $\le0$, so a tree's total profit is its root bonus
$\log(1+S/k)$ minus the losses of its branches. A non-atom branch has a strictly negative profit, but it
might send a larger message and so raise the root bonus. We must show that trade never pays.

\paragraph{The benchmark.} We compare against explicit spiders. For $n-1\ge90$ (so that its at most ten arms
$A_4$ fit) the $A_5/A_4$ spider, with $q\equiv5(n-1)\pmod{11}$ arms $A_4$ and the rest $A_5$, satisfies
\begin{equation}\label{eq:floor}
  \log\pi-(n-1)\Fs\ \ge\ \log\tfrac{26}{23}-\tfrac{10}{960},
\end{equation}
because each $A_4$ costs little profit and sends a larger message than an $A_5$
($y(A_4)=\tfrac3{19}>\tfrac3{23}=y(A_5)$).

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=0.75]
  \begin{scope}
    \node[cen] (o) at (0,0) {};
    \foreach \ang in {90,160,230} {
      \node[v] (a) at (\ang:1.3) {}; \draw (o)--(a);
      \foreach \k in {-1,0,1} {\draw (a)--++(\ang+35*\k:0.6) node[v]{} --++(\ang+35*\k:0.5) node[v]{};}
    }
    \node[v,asix] (x) at (330:1.3) {}; \draw (o)--(x);
    \node[v,asix] (x1) at ($(x)+(330:0.8)$) {}; \draw[asix] (x)--(x1);
    \foreach \k in {-1,0,1} {\draw[asix] (x1)--++(330+40*\k:0.6) node[v,asix]{} --++(330+40*\k:0.5) node[v,asix]{};}
    \draw[asix] (x)--++(260:0.6) node[v,asix]{};
    \node[font=\small,align=center] at (0,-2.9) {not a spider: one branch\\ is not an atom};
  \end{scope}
  \draw[-{Stealth},thick] (3.0,0)--(4.4,0) node[midway,above,font=\small] {beaten by};
  \begin{scope}[xshift=7.5cm]
    \node[cen] (o) at (0,0) {};
    \foreach \ang in {90,162,234,306} {
      \node[v] (a) at (\ang:1.3) {}; \draw (o)--(a);
      \foreach \k in {-1,0,1} {\draw (a)--++(\ang+35*\k:0.6) node[v]{} --++(\ang+35*\k:0.5) node[v]{};}
    }
    \draw (o)--(18:1.2) node[v]{} --(18:1.9) node[v]{};
    \node[font=\small,align=center] at (0,-2.9) {a spider on the\\ same number of vertices};
  \end{scope}
\end{tikzpicture}
\caption{The reduction. Rooted at a vertex of maximum degree, a tree is a spider exactly when every
branch at the root is an atom (leaf, cherry or arm). A non-atom branch (highlighted) always costs more
profit than it can return through the root bonus, so some spider of the same size does strictly better.}
\label{fig:reduction}
\end{figure}

The argument then splits by the root degree $k$ and by $n$.

\subsection{High degree: $k\ge24$}

When the root has many children, the root bonus $\log(1+S/k)$ is nearly linear in $S$ over the relevant
range. Replace it by its tangent line at the spider value $S/k=3/23$ (\cref{fig:tangent}). The slope
prices each unit of message at $\mu=\tfrac{23}{26k}\le\tfrac{23}{624}$, and the profit identity becomes
a sum over branches of
\[
  V_\mu(b)=\bell(b)+\mu\,y_b,
\]
a branch's profit plus the market value of its message. On this range of prices we show that $A_5$
maximizes $V_\mu$ over all branches, and that every non-atom lies below it by at least $\tfrac1{75}$.
(The closest non-atom competitor is a vertex carrying five cherries and one $A_4$: it falls $0.0145$ below at
$\mu=0$ and $0.0152$ below at the largest price $\mu=\frac{23}{624}$.)
So a tree with a non-atom branch has $\log\pi-(n-1)\Fs\le\log\tfrac{26}{23}-\tfrac1{75}$, which is below
the benchmark \eqref{eq:floor} because $\tfrac1{75}>\tfrac{10}{960}$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}
\begin{axis}[width=0.62\textwidth,height=5cm,xlabel={$S/k$},ylabel={root bonus},
  xmin=0,xmax=0.4,ymin=0,ymax=0.36,grid=major,grid style={black!10},
  tick label style={font=\scriptsize},label style={font=\small},
  xtick={0,0.1,0.130434,0.2,0.3,0.4},xticklabels={0,0.1,$\frac3{23}$,0.2,0.3,0.4}]
  \addplot[thick,afour,domain=0:0.4,samples=60] {ln(1+x)};
  \addplot[dashed,afive,domain=0:0.4] {ln(26/23)+(23/26)*(x-3/23)};
  \addplot[only marks,mark=*,mark size=1.8pt,afive] coordinates {(0.130434,0.122602)};
  \node[font=\scriptsize,afour,anchor=north west] at (axis cs:0.27,0.22) {$\log(1+S/k)$};
  \node[font=\scriptsize,afive,anchor=south east] at (axis cs:0.33,0.30) {tangent: price per unit of $S$};
\end{axis}
\end{tikzpicture}
\caption{The high-degree argument replaces the concave root bonus by its tangent at the spider value
$S/k=3/23$, which can only overestimate it. The bonus then becomes linear, and each branch can be judged
on its own: its profit plus the value of its message at a fixed price.}
\label{fig:tangent}
\end{figure}

\begin{inlean}
The envelope statement reduces, through the subaction of \cref{sec:ceiling}, to three per-vertex
inequalities (\lean{surchargeCore\_proved}, \lean{atomCell0Core\_proved}, \lean{atomCellMuCore\_proved})
in \lean{BGSpiderCells.lean}, proved with 22 rational tangent certificates and degree-six Taylor
enclosures of $\log$; the tightest margin is $7.3\cdot10^{-4}$. The result is
\lean{spider\_dominates\_highDegree\_uncond} for $n\ge91$. For $25\le n\le90$ the benchmark
\eqref{eq:floor} is too weak, so \lean{BGHighDegreeSmall.highDegree\_small} compares instead with the
exact best spider from the table of \cref{sec:spiders}, one kernel-checked inequality per $n$.
\end{inlean}

\subsection{Low degree and large $n$: linear deficits}

When $k\le23$ the tangent trick is too crude, and we use size instead. A tree with a non-atom branch
should lose profit in proportion to its size, while the root bonus is bounded. We strengthen the
subaction inequality \eqref{eq:sub} by a small fixed rate $\alpha$ per vertex. A \emph{rate cell} with
degree cap $D$ and rate $\alpha$ is a per-vertex inequality which, telescoped exactly as in
\cref{fig:telescope}, yields a \emph{linear deficit}
\[
  \bell(b)+\varrho_{\mathrm{wit}}(b)\ \le\ -\alpha|b|\qquad\text{for every non-atom branch }b
  \text{ with at most }D-1\text{ children per vertex.}
\]
Atoms are exempt, because $A_5$ has zero profit and cannot lose anything. Then
\[
  \log\pi-(n-1)\Fs\ \le\ R_k-\alpha(n-1),
\]
where $R_k$ bounds what the root can gain; it is computed separately for each root degree $k$, one root
cell per degree. The bound falls under the benchmark floor $\log\frac{26}{23}-\frac1{96}$ once
$n-1>(R_k-\log\frac{26}{23}+\frac1{96})/\alpha$. The largest root constant, $R_2\approx0.3194$, does not
matter, because its rate $\frac1{135}$ is large. The binding case is root degree $6$, where
$R_6\le0.2447$ with $\alpha=\frac1{3700}$ requires $n-1\ge491$ (at $n-1=490$ the inequality fails by
$6.6\cdot10^{-5}$), while degrees $7$ to $23$ need at most $n-1\ge464$ and degrees $2$ to $5$ at most
$n-1\ge298$. That is where the threshold $492$ comes from.

\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
root degree $k$ & $6$--$23$ & $5$ & $4$ & $3$ & $2$\\
cap $D$ & $23$ & $5$ & $4$ & $3$ & $2$\\
rate $\alpha$ & $1/3700$ & $1/2100$ & $1/660$ & $1/420$ & $1/135$\\
\bottomrule
\end{tabular}
\end{center}

\begin{inlean}
\lean{BGSpiderLowDegree.lean}: 32 rate cells and 22 root cells, each a tangent certificate with rational
envelopes (tightest margin $2.8\cdot10^{-4}$), assembled into \lean{spider\_dominates\_lowDegree\_uncond}.
\lean{BGMax.bg\_spider\_reduction} in \lean{BGMaximizer.lean} combines both degree ranges with the
rerooting lemma \lean{exists\_maxRooted} for every $n\ge492$.
\end{inlean}

\subsection{Low degree, $150\le n\le491$: rate cells with credits}

Below $492$ the linear deficit is not yet large enough, and we sharpen it in two ways. First, in a tree
of maximum degree $\le D$ every message satisfies $y\ge 1/(2D-1)$, which narrows the range of messages
each cell must handle. Second, non-atom branches carry a \emph{credit} $\kappa$ depending on their
number of children, $\bell(b)+\varrho_{\mathrm{wit}}(b)\le-\alpha|b|-\kappa(b)$, which they pass up to
the root. The root is then bounded by an explicit knapsack over atoms, certified separately for each
pair $(k,n)$. The comparison spiders are the $A_5/A_4$ benchmark for $n\ge275$; for $150\le n\le274$ the
benchmark is too weak, and the comparison uses spiders $C^cA_5^aA_4^q$ that also carry a few cherries at
the centre.

\begin{inlean}
\lean{BGSpiderMid.lean} proves the generic credited telescoping. The generated files
\lean{BGSpiderMidCellsD2}--\lean{D23} (cells, one file per cap) and \lean{BGSpiderMidRootK2}--\lean{K23}
(root knapsacks, one file per root degree) are the certificates. \lean{BGSpiderMidFinal.lean} assembles
\lean{spider\_dominates\_of\_maxDegreeRoot\_150}, and \lean{BGMax.maximizer\_is\_spider\_150} states the
result for every $n\ge150$.
\end{inlean}

\subsection{Low degree, $7\le n\le149$: the envelope certificate}

For small trees a uniform rate is far too weak, so we compute instead. The object computed is a
\emph{Bellman envelope}: a table $w(m,g)$ that bounds, for every branch of size $m$, its profit plus the
value of its message at price $\mu_g$, where the prices run over a grid (\cref{fig:envelope}).

Fix a rational rate $f$ close to $\Fs$ (it cancels between a tree and a spider of the same size; the
certificate uses $f=28392988613/2^{37}$ and the prices $\mu_g=(g+1)/200$ for $0\le g<100$), put
$V_{\mu}(b)=\log T_b-|b|f+\mu y_b$, and consider a vertex with its children. The function
$x\mapsto\log x+\mu/x$ is concave on the relevant range, so its tangent bounds $V_\mu$ at the vertex by
a constant plus $\sum_cV_{\nu}(c)$ at a new price $\nu$. In words: a vertex's value at price $\mu$ is
controlled by its children's values at a price that the vertex determines. The children's sizes add up
to $m-1$, so the best total over children is a max-plus knapsack over sizes. A table that satisfies all
these knapsack inequalities is a valid envelope by induction on size, and the proof needs only that
finitely many table inequalities hold.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=0.9]
  \foreach \i in {0,...,6} \foreach \j in {0,...,4} {
    \pgfmathsetmacro{\sh}{15+8*\j}
    \fill[afour!\sh] (\i*0.5,\j*0.45) rectangle ++(0.5,0.45);
  }
  \draw[black!40,xstep=0.5,ystep=0.45] (0,0) grid (3.5,2.25);
  \draw (0,0) rectangle (3.5,2.25);
  \node[font=\small,below] at (1.75,0) {size $m$};
  \node[font=\small,rotate=90,above] at (0,1.12) {price $\mu_g$};
  \node[font=\small,above] at (1.75,2.3) {envelope table $w(m,g)$};
  \fill[afive] (3.0,0.9) rectangle ++(0.5,0.45);
  \draw[-{Stealth},thick] (3.8,1.1)--(5.0,1.1);
  \begin{scope}[xshift=6.4cm,yshift=1.9cm]
    \node[v,afive,label=above:{\small entry $(m,g)$}] (p) at (0,0) {};
    \foreach \x/\s in {-1.3/m_1,0/m_2,1.3/m_3} {
      \draw (p)--(\x,-1.1);
      \draw[fill=coolsoft] (\x,-1.1)--++(-0.4,-0.8)--++(0.8,0)--cycle;
      \node[font=\scriptsize] at (\x,-2.15) {$w(\s,\nu)$};
    }
    \node[font=\small,align=left,anchor=west] at (1.9,-0.9)
      {tangent step + knapsack:\\[2pt] $w(m,g)\ \ge\ \text{const}+\!\!\max\limits_{m_1+m_2+\cdots=m-1}\sum_i w(m_i,\nu)$};
  \end{scope}
\end{tikzpicture}
\caption{The envelope certificate. A table indexed by branch size and price is valid if every entry
dominates the tangent-step bound computed from smaller entries; induction on size then bounds every
branch. The table for $n\le149$ is stored in fixed point and checked entry by entry by the Lean kernel.}
\label{fig:envelope}
\end{figure}

We cover root degrees $2\le k\le23$, using separate tables for caps
$C\in\{1,\dots,8,12,16,22\}$ on the number of children of a vertex (so vertex degree at most $C+1$); roots of degree $\ge24$ are handled by the high-degree argument. The
final root inequality, with at least one non-atom child, is compared against certified lower bounds for
explicit spiders.

\begin{inlean}
This is the most computation-heavy part of the proof, and its organization is dictated by how the Lean
kernel evaluates. The theory is in \lean{BGEnvCert/}: \lean{Tangent} (the tangent step), \lean{Envelope}
(the induction on size), \lean{Sound} (a passing Boolean check implies the real inequalities),
\lean{Spider} (certified spider values) and \lean{AssembleK} (combining the caps). The data is in
\lean{BGEnvCert/G149/}: 57 generated files. Tables are fixed point with 34 fractional bits, packed as
lanes of large natural numbers, and each check is a Boolean function evaluated by \lean{decide +kernel}.
The file \lean{MainK} assembles them into \lean{envcertK}, and
\lean{BGMaximizerSmall.maximizer\_is\_spider\_small} gives the result for $7\le n\le149$.
\Cref{sec:telperion} explains why the data is split the way it is.
\end{inlean}

\subsection{The smallest trees, and the summary}

For $4\le n\le6$ there are few enough trees to evaluate every one exactly over $\mathbb{Q}$. The
maximizers are the paths $P_4,P_5,P_6$, which are spiders; the formal proof checks that the tabled spider is
optimal at these sizes.

\begin{theorem}\label{thm:reduction}
For every $n\ge7$, every tree on $n$ vertices that maximizes $\pi$ is, after rerooting at a vertex of
maximum degree, a spider. For $n\ge492$ every tree on $n$ vertices is weakly beaten by a spider on $n$
vertices.
\end{theorem}

\begin{inlean}
\lean{BGMaximizerTiny.lean} enumerates trees for $n\le6$ by a fuel-bounded structural recursion (the
kernel does not efficiently unfold well-founded recursion) and evaluates them with a $\mathbb{Q}$ copy of
the cavity recursion, \lean{cavQ}, proved equal to the real one by \lean{cavQ\_cast}. The three range
theorems of \cref{thm:reduction} are \lean{maximizer\_is\_spider\_small}, \lean{maximizer\_is\_spider\_150}
and \lean{bg\_spider\_reduction}. Existence of a maximizer at each size, which the argument needs, is
\lean{BGMaximizerMid.exists\_max\_tree}: there are finitely many trees on $n$ vertices.
\end{inlean}

\section{The best spider}\label{sec:spiders}

We now optimize over spiders. By \eqref{eq:root} and the table of atoms, a spider's value has a closed
form, and the problem becomes a question about integers.

\subsection{The closed form and the balance identity}

A spider is described up to isomorphism by the multiset of its centre's children, and
\[
  F=\Big(\frac32\Big)^{c+\sum j}\prod_{\text{arms}}\alpha_j\cdot\Big(1+\frac{c/3+\sum b_j}{D}\Big),
  \qquad \alpha_j=\frac{4j+3}{3(j+1)},\quad b_j=\frac{3}{4j+3},
\]
where $c$ is the number of cherries at the centre, the product and sum run over the arms (leaves being
$A_0$, with $\alpha_0=b_0=1$), and $D$ is the degree of the centre. The first factor is fixed by $n$ up
to the number of arms, so the optimization is a balance between the arm factors $\alpha_j$ and the
bracket.

\begin{lemma}[balance]\label{lem:balance}
Put $Q_\kappa(x,y)=\alpha_x\alpha_y(\kappa+b_x+b_y)$. For integers $k,t\ge0$,
\[
  Q_\kappa(k+t+1,k+1)-Q_\kappa(k+t+2,k)=\frac{(t+1)\big((\kappa-3)(8k+4t+15)+3\big)}{9(k+1)(k+2)(k+t+2)(k+t+3)}.
\]
Consequently, if $D\ge3$, moving a cherry from an arm to an arm at least two smaller strictly increases
$F$, and in every maximizer with $D\ge3$ all arm sizes (leaves included) differ by at most one.
\end{lemma}

\begin{proof}
The move (\cref{fig:balance}) keeps $n$, $D$ and the power of $\tfrac32$, and multiplies $F$ by
$Q_\kappa(\text{new})/Q_\kappa(\text{old})$ with $\kappa=D+R_0\ge3$, where $R_0$ is the message sum of the
other children. The right side of the identity is then positive. The identity itself is a polynomial
identity in $k,t,\kappa$.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=0.8]
  \newcommand{\arm}[4]{%
    \node[v,#4] (A) at (#1,#2) {};
    \foreach \k in {1,...,#3} {
      \pgfmathsetmacro{\t}{90+(\k-(#3+1)/2)*24}
      \draw (A)--++(\t:0.6) node[v]{} --++(\t:0.45) node[v]{};
    }
  }
  \begin{scope}
    \node[cen] (o) at (0,-1.2) {};
    \draw (o)--(-1.3,0); \draw (o)--(1.3,0);
    \arm{-1.3}{0}{6}{afive}
    \arm{1.3}{0}{2}{afour}
    \node[font=\small] at (0,-1.9) {$A_{6}$ and $A_{2}$};
    \draw[-{Stealth},afive,thick] (-0.9,1.35) to[bend left=35] node[above,font=\scriptsize]{move one cherry} (1.0,1.35);
  \end{scope}
  \draw[-{Stealth},thick] (3.0,-0.3)--(4.3,-0.3) node[midway,above,font=\small] {$F$ increases};
  \begin{scope}[xshift=7.3cm]
    \node[cen] (o) at (0,-1.2) {};
    \draw (o)--(-1.3,0); \draw (o)--(1.3,0);
    \arm{-1.3}{0}{5}{afive}
    \arm{1.3}{0}{3}{afour}
    \node[font=\small] at (0,-1.9) {$A_{5}$ and $A_{3}$};
  \end{scope}
\end{tikzpicture}
\caption{The balance move of \cref{lem:balance}, shown with $k=2$, $t=2$ (the centre's other children
are not drawn). Whenever the centre has at least three children, evening out two arms whose sizes differ
by two or more strictly increases the ratio. So a best spider has all its arms of two consecutive sizes.}
\label{fig:balance}
\end{figure}

Two further exact exchanges are used: two leaves at the centre are never better than one cherry, and a
general local-exchange criterion that is affine in $R_0$, and so reduces to checking two quadratics in
the number $D_0$ of other children.

\begin{inlean}
\lean{BGSpiderOpt.lean} models a spider as a list of children with the closed-form value \lean{F} over
$\mathbb{Q}$ and proves \lean{balance\_identity}, \lean{F\_balance\_lt}, \lean{balanced\_of\_isMax}
and \lean{F\_leafpair\_lt}; the general exchange criterion \lean{F\_exchange\_lt} is in
\lean{BGSpiderStruct.lean}. The link to real trees is
\lean{BGSpiderRule.Aobj\_spiderU}: for the tree \lean{spiderU l} built from a child list \lean{l},
\lean{Aobj} equals \lean{F l}.
\end{inlean}

\subsection{Sizes up to 491: a kernel sweep}

By \cref{lem:balance}, a maximizer with $D\ge3$ is determined by four numbers $(c,s,a,b)$: $c$ cherries,
$a$ arms $A_s$ and $b$ arms $A_{s+1}$. For each $n$ there are at most about thirty thousand such configurations ($30{,}135$ at $n=491$),
plus the configurations with $D\le2$. Each value has an explicit integer numerator and denominator. For
each $n\le491$ the kernel compares every candidate against the table entry by a cross-multiplied
inequality of natural numbers.

At $n=21$ two non-isomorphic spiders tie ($C^{10}$ and $C^3A_3^2$); the table records $C^3A_3^2$. The
table also shows how varied small maximizers are. Below $n=46$ arms of every size from one to eight
appear, with up to nine cherries at the centre (at $n=19$). From $n=46$ on every arm is an $A_4$, $A_5$ or $A_6$,
but a few cherries remain at the centre until $n=333$, and the $A_4$/$A_6$ choice keeps shifting until
$n=2319$.

\begin{inlean}
\lean{BGSpiderTable.lean} proves the soundness of the check (\lean{spider\_opt\_of\_check}); the table
itself is \lean{BGSpiderTableData.tabData}, and the 46 generated files \lean{BGSpiderTableChunk\_*} run
the check for between three and $130$ sizes each (the first covers $4\le n\le133$), as small kernel
declarations for each $n$ (the table value, blocks of rows, and the remaining cases) glued into the check
for that $n$; \lean{BGSpiderTableAll.spider\_opt\_table} assembles them. The table
rows are printed in \cref{app:table}, generated from the Lean file itself.
\end{inlean}

\subsection{Sizes from 492: structure, then 223 certificates}

For large $n$ a sweep is impossible, so we argue. Let $l$ be a spider maximizing $F$ with $n\ge492$. A
sequence of exchanges pins down its shape:
\begin{enumerate}
\item the centre has at least three children (otherwise a global bound shows it is far from optimal);
\item no arm $A_j$ has $j\ge13$: split it into $A_{j-11}$ and two $A_5$'s;
\item no arm has $7\le j\le12$: trade eleven $A_j$'s for $2j+1$ copies of $A_5$, and compare globally
  with the rule spider;
\item at most eight cherries: nine cherries lose to two $A_4$'s;
\item no arm has $j\le3$;
\item hence every arm is $A_4$, $A_5$ or $A_6$; by balance $A_4$ and $A_6$ never occur together; and there
  are at most ten of each.
\end{enumerate}
The global comparison uses the identity $(\prod T)^2=(3/2)^{n-1}\prod h$ with $h(\text{cherry})=1$ and
$h(A_j)=\tfrac23\alpha_j^2$; its tightest instance is $24.45<28.43$.

What remains is a finite list of shapes whose sizes grow with $n$. A candidate is determined by its
counts $(c,k_4,k_5,k_6)$, and
\[
  F=\Phi(c,k_4,k_5,k_6)=\Big(\frac32\Big)^{c}G_4^{k_4}G_5^{k_5}G_6^{k_6}
  \Big(1+\frac{c/3+k_4B_4+k_5B_5+k_6B_6}{c+k_4+k_5+k_6}\Big)
\]
with $G_4=\tfrac{513}{80}$, $G_5=\tfrac{621}{64}$, $G_6=\tfrac{6561}{448}$, $B_4=\tfrac3{19}$,
$B_5=\tfrac3{23}$, $B_6=\tfrac19$. The triple $(c,k_4,k_6)$ fixes the residue class $s$, hence the rule
winner's counts. After dividing out a common power of $G_5$, the comparison
$\Phi(\text{candidate})\le\Phi(\text{winner})$ becomes $P(m)\ge0$ for an explicit quadratic $P$ in the
common number $m$ of five-cherry arms. There are 189 triples and 223 certificates. 221 of them write
$P(L+t)$ with nonnegative coefficients in $t$, which is visibly positive for every $t\ge0$. The other
two, the competitions that decide the thresholds $722$ and $2319$, write it in the Bernstein basis on a
bounded interval, because there the rival really does win outside the interval (\cref{fig:race}).

\begin{figure}[htbp]\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 1,horizontal sep=16mm},
  width=0.48\textwidth,height=5cm,xlabel={$n$},grid=major,grid style={black!10},
  tick label style={font=\scriptsize},label style={font=\small},title style={font=\small},
  scaled x ticks=false]
\nextgroupplot[title={$s=3$: $A_4^8$ against $A_6^3$},ylabel={$10^6\,(F_{A_4}/F_{A_6}-1)$},
  xmin=550,xmax=1000,ymin=-1000,ymax=1150]
  \addplot[only marks,mark=*,mark size=1pt,afour] table[x=n,y=d] {race_s3.dat};
  \draw[black!60] (axis cs:550,0)--(axis cs:1000,0);
  \draw[dashed,afive] (axis cs:727.5,-1000)--(axis cs:727.5,1150);
  \node[font=\scriptsize,afive,anchor=west] at (axis cs:740,800) {switch: $722\mid733$};
\nextgroupplot[title={$s=4$: $A_4^7$ against $A_6^4$},
  xmin=1600,xmax=3000,ymin=-250,ymax=520]
  \addplot[only marks,mark=*,mark size=0.8pt,afour] table[x=n,y=d] {race_s4.dat};
  \draw[black!60] (axis cs:1600,0)--(axis cs:3000,0);
  \draw[dashed,afive] (axis cs:2324.5,-250)--(axis cs:2324.5,520);
  \node[font=\scriptsize,afive,anchor=west] at (axis cs:2350,380) {switch: $2319\mid2330$};
\end{groupplot}
\end{tikzpicture}
\caption{The two late switches in the rule. In residue classes $s=3$ and $s=4$ the maximizer uses $A_4$'s
until the relative advantage of $A_6$'s, which grows slowly with $n$, overtakes it. The margins are tiny:
at the last size before each switch the $A_4$ spider wins by $2.0\cdot10^{-5}$ and $3.6\cdot10^{-6}$ in
relative terms. The two Bernstein-basis certificates prove these signs exactly on each side.}
\label{fig:race}
\end{figure}

\begin{inlean}
\lean{BGSpiderStruct.structProp\_492} proves the shape constraints (the local exchanges close by
\lean{nlinarith} once certain quadratics are shown positive). \lean{BGSpiderCandBase.lean} defines
$\Phi$ and $P$. The generated files \lean{BGSpiderCandCells0}--\lean{8} hold the certificates, one file
per cherry count, each checked by \lean{ring} (the identity) and \lean{norm\_num} (the signs), and
\lean{BGSpiderCand.candProp\_492} assembles the 189 cases. \lean{BGSpiderRule.bg\_maximizer\_of}
combines these with the reduction, and \lean{BGMaximizerFinal.bg\_maximizer} is the theorem for
$n\ge492$.
\end{inlean}

Together, \cref{thm:reduction} and this section prove \cref{thm:main}.

\section{What exactly the Lean theorem says}\label{sec:lean}

The main theorem in Lean is
\begin{verbatim}
theorem R3Cert.BGMaximizerAll.bg_maximizer_all (n : Nat) (h4 : 4 <= n) :
    usize (bgMax n) = n /\ forall t : UTree,
      usize t = n -> Aobj t <= Aobj (bgMax n)
\end{verbatim}
and its companion \lean{bg\_maximizer\_all\_perm} states the same inequality for the permanent of the
Laplacian divided by the product of degrees, computed on the realized graphs. The proof of
\lean{bg\_maximizer\_all} is a ten-line case split on $n$ that calls the four range theorems. What a
reader must trust is not that proof (the kernel checked it) but the definitions it is about:

\begin{itemize}
\item \lean{UTree} is the type of finite rooted trees, built by \lean{node} from a list of subtrees, and
  \lean{usize} counts vertices. Every finite tree, rooted anywhere, is a \lean{UTree}; rerooting is
  handled inside the proof, so the quantifier really ranges over all trees.
\item \lean{Step3.realize (dtRealize t)} turns $t$ into an explicit edge list, and \lean{aGraph} turns
  that into a Mathlib \lean{SimpleGraph} on its vertex type.
\item \lean{lapl G} is the matrix with $\deg i$ on the diagonal, $-1$ on edges and $0$ elsewhere, and
  \lean{Matrix.permanent} is Mathlib's permanent.
\item \lean{Aobj t} is the weighted matching sum of the realized tree, and \lean{pi\_utree} proves that
  it equals \lean{(lapl (aGraph ...)).permanent} divided by the product of the degrees.
\item \lean{bgMax n} is \lean{spiderU (tab n)} for $n\le491$ and \lean{spiderU (W n)} otherwise, where
  \lean{tab} reads the table \lean{BGSpiderTableData.tabData} and \lean{W} implements the rule of
  \cref{thm:main}.
\end{itemize}

So \lean{bg\_maximizer\_all\_perm} states: for every $n\ge4$ and every tree $t$ on $n$ vertices,
$\per L/\prod\deg$ of $t$ is at most that of $\mathrm{bgMax}(n)$, with the permanent and the degrees read
off the actual graph. The file \lean{AxiomGuard.lean} prints the axioms of the 20 headline theorems. A
\lean{sorry} anywhere in their dependencies would appear there as \lean{sorryAx}, and a
\lean{native\_decide} as \lean{Lean.ofReduceBool}.

\paragraph{The same theorem in Mathlib's vocabulary.} Because \lean{UTree} and \lean{Aobj} are ours,
the repository also states the result using only Mathlib's definitions on the graph side, in the file
\texttt{formalization/Statement.lean}:
\begin{verbatim}
theorem brualdi_goldwasser_upper (n : Nat) (h4 : 4 <= n) {V : Type} [Fintype V]
    [DecidableEq V] (G : SimpleGraph V) [DecidableRel G.Adj] (hG : G.IsTree)
    (hV : Fintype.card V = n) :
    (G.lapMatrix R).permanent / (prod v, (G.degree v : R))
      <= (F (bgChildren n) : R)
\end{verbatim}
together with \lean{brualdi\_goldwasser\_attained}: some tree on \lean{Fin n} has ratio exactly
\lean{F (bgChildren n)}. Here \lean{IsTree}, \lean{lapMatrix} (degree matrix minus adjacency matrix),
\lean{Matrix.permanent} and \lean{degree} are Mathlib's, and the only definitions of ours a reader must
check are the closed form \lean{F} of \cref{sec:spiders} and the list of the centre's children
\lean{bgChildren n} (the table for $n\le491$, the rule for $n\ge492$). The bridge is three short
modules: \lean{TreePaths} proves that every Mathlib tree is isomorphic to the path graph of a
\lean{UTree} of the same size (by removing a leaf, using Mathlib's
\lean{IsTree.exists\_vert\_degree\_one\_of\_nontrivial}, and re-attaching it as a new last child);
\lean{TreeBridge} proves that this path graph is the realized graph; and \lean{BGStatement} proves that the
Laplacian ratio is invariant under graph isomorphism and assembles the two theorems.

\paragraph{Uniqueness.} The theorem above gives \emph{a} maximizer. That it is unique up to isomorphism
(except at $n=21$, where exactly two non-isomorphic trees attain the maximum) was first established by
exact computation for $n\le491$ (\cref{sec:indep}) and for $n\ge2320$ by an exact rational certificate. It
is now also formalized, in the separate library \texttt{formalization/BGUnique}, and checked by Lean's
kernel (\lean{bg\_maximizer\_unique\_mathlib} for $n\ne21$ and \lean{bg\_maximizers\_21\_mathlib} for
$n=21$, stated with Mathlib's \lean{IsTree}, \lean{lapMatrix} and graph isomorphism). A Comparator
challenge for it is in the repository: Comparator confirms that the solution proves exactly the
challenge's statements with the standard axioms, but its kernel replays were not completed, so no
second-kernel verdict is claimed for uniqueness.

\section{Certificates and Telperion}\label{sec:telperion}

Most of the proof's bulk is data: envelope tables, rate-cell constants, table rows, polynomial
coefficients. We produce it with generators written in Python using exact integer and rational
arithmetic, and we never trust the generators. Each certificate is a Lean file whose checks the kernel
evaluates, so a wrong certificate is simply a failed build.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[node distance=6mm,font=\small,arr/.style={-{Stealth[length=2mm]},thick}]
  \node[box,fill=black!5] (gen) {generator\\ \scriptsize Python, exact arithmetic};
  \node[box,fill=black!5,right=of gen] (cert) {certificate\\ \scriptsize tables, constants,\\ \scriptsize polynomials};
  \node[box,fill=black!5,right=of cert] (file) {Lean file\\ \scriptsize data + checks};
  \node[box,fill=soft,right=14mm of file] (ker) {Lean kernel\\ \scriptsize evaluates, type-checks};
  \node[box,fill=coolsoft,below=9mm of cert] (frz) {frozen record\\ \scriptsize hashes, byte-for-byte diff};
  \draw[arr] (gen)--(cert); \draw[arr] (cert)--(file); \draw[arr] (file)--(ker);
  \draw[arr,dashed] (cert)--(frz);
  \begin{scope}[on background layer]
    \node[draw=black!40,dashed,rounded corners,fit=(gen)(cert)(file)(frz),inner sep=6pt,
      label={[font=\scriptsize,text=black!60]above:untrusted: a bug here can only cause a failed build}] {};
    \node[draw=afive,thick,rounded corners,fit=(ker),inner sep=6pt,
      label={[font=\scriptsize,text=afive]above:trusted}] {};
  \end{scope}
\end{tikzpicture}
\caption{The certificate pipeline. Only the kernel is trusted. The frozen record lets anyone regenerate a
family from scratch and confirm that the Lean files in the repository are exactly what the generator
produces.}
\label{fig:pipeline}
\end{figure}

The certificates are packaged with Telperion, a pipeline built on exactly that division of labour: an
untrusted \emph{emitter} produces a certificate, a small adapter renders it as Lean, and the Lean kernel
is the only trusted component (\cref{fig:pipeline}). For each certificate family the repository contains
the generator, a \emph{frozen} copy of its output with hashes, and a driver that regenerates the family
from scratch and compares it byte for byte, both with the frozen copy and with the files in the
formalization:

\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
family & Lean files & content \\
\midrule
\texttt{spider\_table} & 48 & table rows and the per-$n$ sweep, $n\le491$ \\
\texttt{envcert\_g149} & 57 & envelope tables, tangents, spider bounds, $7\le n\le149$ \\
\texttt{mid\_cells} & 45 & credited rate cells and root knapsacks, $150\le n\le491$ \\
\texttt{cand\_certs} & 10 & the 223 polynomial certificates, $n\ge492$ \\
\bottomrule
\end{tabular}
\end{center}

The byte-for-byte check matters for review. A reader does not have to read 57 files of packed integers;
it is enough to read the generator, run it, and see that it reproduces the files the kernel checked. And
even that is only needed to understand the proof, not to trust it: the kernel's verdict does not depend
on how the data was produced.

\paragraph{Making the kernel do it.} Three facts about the Lean kernel shaped the certificates.
\begin{enumerate}[label=(\roman*)]
\item The kernel unfolds definitions by well-founded recursion very slowly, so every recursive check is
  structural, with an explicit fuel parameter.
\item It does not share the evaluation of repeated argument subterms: a loop state used twice is
  evaluated twice, and a chain of such loops blows up. We emit literal constants, and force evaluation of
  natural numbers before passing them on (\lean{BGEnvCert.Force}).
\item Arithmetic in $\mathbb{Q}$ is slow in the kernel, so large checks use natural numbers and fixed
  point, and only small ones use $\mathbb{Q}$.
\end{enumerate}
We use \lean{decide +kernel} and never \lean{native\_decide}, so the compiler is not trusted. Because the
kernel keeps every intermediate term of a declaration in memory, large checks are split into many small
theorems and many files, and a unifying file assembles them. Even so, the heaviest files need
up to about $63$\,GB each. The sharding is what makes the proof checkable on a single large workstation.

\section{Independent computations}\label{sec:indep}

None of the following is needed for the Lean proof. They are independent checks of the answer by
entirely different methods.

\begin{itemize}
\item \emph{Certified search, $n\le491$.} A bottom-up search over all rooted trees, with no degree cap,
  storing every quantity as an outward-rounded interval and discarding a partial state only when it is
  provably strictly beaten in every completion. Surviving candidates are re-evaluated in exact rational
  arithmetic. For every $n\le491$ the exact maximum equals the table value, and \emph{every} maximizing
  tree is a spider. (952\,s on one core.)
\item \emph{Brute force.} Exact enumeration of all non-isomorphic trees agrees for $n\le18$.
\item \emph{A second kernel.} The repository contains a challenge/solution pair for the Lean FRO's
  Comparator~\cite{Comparator}: the challenge states \lean{brualdi\_goldwasser\_upper} and
  \lean{brualdi\_goldwasser\_attained} with \lean{sorry} and imports only the definitions of the answer.
  Comparator checks that the solution proves exactly those statements, using only the three standard
  axioms, and replays the exported proof both in Lean's kernel and in nanoda~\cite{nanoda}, an
  independent implementation of the Lean kernel in Rust. This check has passed twice. On 27 September 2026,
  at commit \texttt{295d0ac}, both kernels accepted the solution (5.1 hours, 63\,GB peak memory). On
  8 October 2026 it was re-run at commit \texttt{a77678d}, after the spider-table checks were split into
  small per-$n$ kernel declarations, and both kernels again accepted the solution (2.7 hours, 56\,GB peak
  memory). Both runs were on macOS, where Comparator's Linux sandbox was replaced by a pass-through shim,
  and Comparator has not yet been run in CI. These results refer to the proof terms of the two commits named; every
  later commit is checked by Lean's kernel in the ordinary build.
\item \emph{Spider optimization.} An exhaustive exact optimization over the spider family for
  $n\le2400$, together with an exact rational certificate for $n\ge2320$, agrees with the table and the
  rule; an exact Pareto dynamic programme over the family with no balance assumption agrees for
  $n\le600$.
\end{itemize}

\section{Discussion}\label{sec:discussion}

\Cref{thm:main} answers the question Brualdi and Goldwasser asked. In this section we look at what the
answer says: about the shape of extremal trees, about the size of the maximum, about where the problem
sits among extremal problems on trees, and about permanents and methods more generally. We end with
what remains open. Unless stated otherwise, everything below is a consequence of \cref{thm:main} and the
closed form of \cref{sec:spiders}; the few statements that go beyond it are labelled as questions or
heuristics.

\subsection{The shape of the maximizer}

\paragraph{One hub, bounded depth.} Every maximizer is a spider, so every vertex is within distance
three of the centre and the diameter is at most $6$. (Among the maximizers in \cref{app:table} and those
given by the rule, the diameter is exactly $6$ once the centre carries two arms with cherries.) This is
a sharp contrast with the permanent itself: Brualdi and Goldwasser showed that $\per L(T)$ is largest for
the path, whose diameter is $n-1$. Dividing by $\prod_v\deg v$ does not merely rescale the problem; it
moves the extremal trees from maximal diameter to bounded diameter. At the other end, the minimum of
$\pi$ is attained by the star~\cite{BG1984}. So both extremes of the Laplacian ratio have a single hub:
the star, whose hub carries leaves, and the spider of five-cherry arms, whose hub carries second-level
hubs.

\paragraph{The degree profile.} For large $n$ the maximizer is made of $\lfloor(n-1)/11\rfloor-O(1)$
copies of the eleven-vertex block $A_5$, plus at most ten defect arms $A_4$ or $A_6$. Its degree sequence is
therefore, up to $O(1)$ vertices: about $5n/11$ leaves, about $5n/11$ vertices of degree $2$, about $n/11$
vertices of degree $6$, and a single vertex, the centre, of degree about $n/11$. Exactly one vertex has
unbounded degree. The degree-$6$ vertices are where the optimization happens: an arm vertex with $j$
cherries balances the number of cherries it collects against the degree it pays for them, and $j=5$ is
the unique best balance (\cref{fig:rates}).

\paragraph{Rigidity.} For large $n$ the maximizer is a star of identical blocks with a bounded number
of defects, and the defects are dictated by $n\bmod11$. This is the typical shape of answers in ergodic
optimization, where an optimal orbit is periodic and a subaction certifies it~\cite{Bousch2001,Jenkinson2019},
and indeed that is how the growth-rate proof works: the potential $\varrho_{\mathrm{wit}}$ is tight exactly
on the three vertex types of the optimal block (\cref{sec:ceiling}).

\paragraph{Why the problem resisted guesses.} The earlier conjectures were natural extrapolations from
small trees, and \cref{app:table} shows why that is treacherous. For small $n$ the maximizer wanders
through arms of many sizes, with many cherries at the centre. It settles into $A_4$'s, $A_5$'s and
$A_6$'s only at $n=46$, keeps a few centre cherries until $n=333$, and the choice between $A_4$'s and
$A_6$'s keeps changing until $n=2319$. The Wu--Dong--Lai formulas are exactly right up to $n=22$ (and for
even $n$ up to $34$), so the conjecture was well supported by the data one could reasonably compute by
hand; it simply described a regime that ends early.

\subsection{The size of the maximum}

\Cref{thm:growth} pins the growth rate but leaves a factor of about $16$ between its lower and upper
constants. \Cref{thm:main} removes it: the maximum is known exactly for every $n$, and its normalized
value converges along each residue class.

\begin{corollary}\label{cor:constant}
Let $\rho=(621/64)^{1/11}$, and put
\[
  \delta_4=\frac{T(A_4)}{\rho^{9}}=\frac{513/80}{\rho^{9}}\approx0.9989741,\qquad
  \delta_6=\frac{T(A_6)}{\rho^{13}}=\frac{6561/448}{\rho^{13}}\approx0.9984859 .
\]
\begin{enumerate}
\item For every $n\equiv1\pmod{11}$ with $n\ge254$,
\[
  \max_{|T|=n}\pi(T)=\frac{26}{23}\Big(\frac{621}{64}\Big)^{(n-1)/11}.
\]
\item For each residue $s=6(n-1)\bmod11$, as $n\to\infty$ within the class,
\[
  \frac{\max_{|T|=n}\pi(T)}{\rho^{\,n-1}}\ \longrightarrow\ c_s=\frac{26}{23}\,\delta_4^{\,k_4(s)}\,\delta_6^{\,k_6(s)},
\]
where $k_6(s)=s$, $k_4(s)=0$ for $1\le s\le4$; $k_4(s)=11-s$, $k_6(s)=0$ for $5\le s\le10$; and
$k_4(0)=k_6(0)=0$. In particular
\[
  \limsup_{n\to\infty}\frac{\max\pi}{\rho^{n-1}}=\frac{26}{23}\approx1.130435,\qquad
  \liminf_{n\to\infty}\frac{\max\pi}{\rho^{n-1}}=c_5=\frac{26}{23}\delta_4^{\,6}\approx1.123494 .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
For $n\equiv1\pmod{11}$ we have $s=0$, and for $254\le n\le491$ the table, and for $n\ge492$ the rule,
gives the spider $A_5^{k}$ with $k=(n-1)/11$. Its value is $T(A_5)^k(1+y(A_5))=(621/64)^k\cdot\tfrac{26}{23}$,
since every arm sends the message $\tfrac3{23}$. For general $s$ and $n\ge2320$ the rule gives $k_4$ arms
$A_4$, $k_6$ arms $A_6$ and $k_5$ arms $A_5$ with $n-1=9k_4+11k_5+13k_6$, so
\[
  \frac{F}{\rho^{\,n-1}}=\delta_4^{k_4}\,\delta_6^{k_6}\Big(1+\frac{k_4\cdot\frac3{19}+k_5\cdot\frac3{23}+k_6\cdot\frac19}{k_4+k_5+k_6}\Big),
\]
and the bracket tends to $1+\tfrac3{23}=\tfrac{26}{23}$ because $k_4,k_6$ are bounded while $k_5\to\infty$.
\end{proof}

\begin{table}[h]\centering\footnotesize\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}l*{11}{c}@{}}
\toprule
$s$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
\midrule
$c_s$ & 1.13043 & 1.12872 & 1.12701 & 1.12531 & 1.12360 & 1.12349 & 1.12465 & 1.12580 & 1.12696 & 1.12812 & 1.12928\\
\bottomrule
\end{tabular}
\caption{The limit of $\max\pi/\rho^{n-1}$ in each residue class $s=6(n-1)\bmod11$ (\cref{cor:constant}). These are the
eleven levels visible at the right of \cref{fig:ratio}.}
\label{tab:cs}
\end{table}

So the maximum is $c_{s(n)}\rho^{\,n-1}(1+O(1/n))$, with eleven explicit constants, all within $0.7\%$ of
each other. The period-$11$ oscillation in \cref{fig:ratio} is exactly this: each class carries a fixed
number of defect arms, and each defect costs a factor $\delta_4$ or $\delta_6$, about one part in a
thousand. The first part of the corollary is also a pleasant closed form: for $n\equiv1\pmod{11}$ the
answer to Brualdi and Goldwasser's question is a single power of a rational number, times $\tfrac{26}{23}$.
(The corollary is not stated separately in Lean, but it is a finite computation from the formal
theorem and the closed form $F$.)

\paragraph{Where the late switches come from.} The two switches in the rule, at $n=722$ and $n=2319$
(\cref{fig:race}), have a simple explanation. In a class $s\in\{1,2,3,4\}$ the remainder can be absorbed
either by $s$ arms $A_6$ or by $11-s$ arms $A_4$. In the bulk, the sixes are cheaper: the fours cost
$(11-s)\log(1/\delta_4)$ and the sixes cost $s\log(1/\delta_6)$, and for $s\le4$ the former is larger. But
fours send larger messages to the centre ($\tfrac3{19}>\tfrac3{23}>\tfrac19$), and the root bonus
$\log(1+R/D)$ rewards that by an amount proportional to $1/D$, where $D\approx n/11$ is the centre degree.
So the fours win while $D$ is small and lose once the bonus has decayed below the bulk difference. Equating
the two to first order predicts switches near $n\approx738$ for $s=3$ and $n\approx2335$ for $s=4$, against
the true switches at $722\mid733$ and $2319\mid2330$; for $s=2$ it predicts about $449$, against the true
switch at $423\mid434$ (below $492$, where the table takes over). The heuristic explains the thresholds;
the certificates of \cref{sec:spiders} are what prove them.

\subsection{Where the problem sits among extremal problems on trees}

Many classical tree invariants have the path and the star as their extremal trees. The number of
matchings (the Hosoya index), for example, is largest for the path and smallest for the
star~\cite{WagnerGutman2010}. Csikvári's generalized tree shift~\cite{Csikvari2010} explains a great deal of
this: it is a partial order on trees with the path at the bottom and the star at the top, and many
invariants (the number of closed walks, the spectral radius, the Estrada index and others) are monotone
along it, so their extremes are forced to be the path and the star.

The Laplacian ratio is a weighted count of matchings, but it is not of this kind. Its minimum is the
star, the top of the poset; if it were monotone along the poset its maximum would be the path, and it is
not. The weight $1/(\deg u\deg v)$ on each matched edge is what breaks monotonicity: it rewards matchings
near low-degree vertices, but low degree limits how many edges a vertex can contribute. The result is an
extremal tree that is neither a path nor a star, and whose shape depends on $n$ modulo $11$. This suggests
a natural family of problems in between.

\begin{itemize}
\item For $\alpha\ge0$ let $\pi_\alpha(T)=\sum_M\prod_{uv\in M}(\deg u\deg v)^{-\alpha}$. Then $\pi_0$ is
  the Hosoya index, maximized by the path, and $\pi_1=\pi$ is maximized by spiders of five-cherry arms.
  How does the maximizer move as $\alpha$ increases from $0$ to $1$ and beyond: through which shapes, and
  at which values of $\alpha$ does it change? The cavity recursion and the subaction method apply
  verbatim, with $\log\rho$ replaced by an $\alpha$-dependent rate.
\end{itemize}

\subsection{A statistical-physics reading}

By \cref{thm:matchsum}, $\pi(T)$ is the partition function of a monomer-dimer system on $T$ in which a
dimer on the edge $uv$ has activity $1/(\deg u\deg v)$~\cite{HL1972}. In that language, $\log\rho$ is the
largest free energy per vertex that any tree can achieve, and \cref{thm:sharp} says the five-cherry arm is
its unique ``ground state'': the only pendant structure that achieves it exactly. The maximizer is then a
ground-state configuration with the fewest defects that the vertex count allows, and $\log(1/\delta_4)$ and
$\log(1/\delta_6)$ are the energies of the two cheapest defects. The subaction $\varrho_{\mathrm{wit}}$ of
\cref{sec:ceiling} plays the role that calibrated sub-actions play in Aubry--Mather theory and ergodic
optimization~\cite{Bousch2001,Jenkinson2019}: a local certificate that no configuration can beat the
ground state. It would be interesting to know how general this is. For which other weighted matching
problems on trees, or other tree functionals computed by a cavity recursion, is the extremal tree a
periodic arrangement of a single block, certified by a finite piecewise-affine subaction?

\subsection{Permanents}

The permanent is \#P-hard~\cite{Valiant1979}, and its extremal theory is thin: questions of the form
``which matrix in a natural class maximizes the permanent?'' are often hard even when the class is
simple. For Laplacians of trees, the matching-sum formula turns the permanent into a partition function
that factorizes over the tree, and that is what made this problem solvable. The same structure applies
to other matrix functions of trees built from $D$ and $A$. For example, the signless Laplacian $D+A$ of a
tree has the same permanent, since a matched edge contributes $A_{ij}A_{ji}=1$ either way, so
\cref{thm:main} answers the analogous question for it too. Immanants of $L$ interpolate between the
determinant and the permanent, and orderings of trees by such quantities have been
studied~\cite{Csikvari2010}.

For graphs with cycles the matching-sum formula no longer holds: a permutation can follow a cycle of the
graph, and such terms contribute alongside the matchings. Brualdi and Goldwasser also studied bipartite
graphs~\cite{BG1984}, and the maximum of $\per L/\prod\deg$ over connected graphs, or over connected
bipartite graphs, on $n$ vertices is a natural next question. Whether cycles help or hurt, and whether an
analogue of the sharp ceiling holds, we do not know.

\subsection{Method}

Most of the proof is a small number of ideas (the cavity recursion, the subaction, tangent envelopes,
exchange arguments) applied through a large number of verified inequalities. This is a common shape for
extremal results, and such proofs are often hard to check: the ideas are in the paper, but the
inequalities are in a computer program that a referee cannot easily audit. Here every inequality is
checked by the Lean kernel, and every certificate can be regenerated and compared byte for byte. We think
this division, conceptual proof for people and certificate checking for the kernel, is a good model for
computer-assisted extremal combinatorics, and the practical lessons of \cref{sec:telperion} (sharding,
fixed point, structural recursion) apply well beyond this problem. The method also degrades gracefully:
where a uniform argument was too weak (small $n$), it was replaced by a larger certificate rather than
by an unchecked computation.

A related point concerns how the work was done. Much of the exploration, formalization and certificate
engineering was carried out with an AI system. In a project of that kind the natural worry is an
error that no one notices. Formal verification changes that: an error in a certificate or a proof step
is a failed build, not a hidden mistake. The remaining human responsibility, checking that the
definitions and the statement mean what the paper says, is exactly the part that \cref{sec:lean} isolates.

\subsection{What remains}

\begin{itemize}
\item \emph{A conceptual proof of the reduction.} The thresholds $150$, $491$ and $492$ are artefacts of
  the method. A direct argument that every maximizer is a spider, for all $n$, would be more
  illuminating than the certificates, and would probably say something about when cavity-recursion
  optimizers are ``star-shaped''.
\item \emph{The interpolating family $\pi_\alpha$.} Which trees maximize $\pi_\alpha$, and where does the
  maximizer change shape?
\item \emph{Constrained versions.} Trees of maximum degree at most $\Delta$ (the rate cells of
  \cref{sec:reduction} already work under degree caps), trees with a prescribed degree sequence, and trees
  with a given diameter, the constraint under which the minimum was studied~\cite{Wu2024}.
\item \emph{Graphs with cycles.} Bipartite and general connected graphs, as above.
\item \emph{Independent review.} The kernel checks the deductions; human review of the statement and the
  definitions is still needed, and welcome.
\end{itemize}

\section{Limitations}

\begin{itemize}
\item The result has not been refereed. The Lean kernel checks the deductions; the correspondence
  between the formal definitions and the mathematical statement (\cref{sec:lean}) is what a human
  reviewer should check.
\item The proof is long and mostly computational. We do not have a short conceptual proof that the
  maximizer is a spider, only per-vertex inequalities verified by certificate.
\item Uniqueness is checked by Lean's kernel only; the second-kernel check covers the maximum and the
  maximizer, not uniqueness.
\item The trusted base is the Lean kernel, Mathlib's definitions of the permanent and of simple graphs,
  and our definitions listed in \cref{sec:lean}.
\item The full build needs a machine with about $96$\,GB of memory (the heaviest certificate file alone
  peaks at $63$\,GB) and takes one to two hours on a recent workstation.
\end{itemize}

\section{Reproducing the results}

The repository \url{https://github.com/DrMurphyIsIn/brualdi-goldwasser} contains the Lean project
(Lean \texttt{v4.32.0}, Mathlib), the certificate generators with their frozen outputs, the Telperion
engine, the source of this paper and a project page with an interactive version of \cref{thm:main}
(\url{https://drmurphyisin.github.io/brualdi-goldwasser/}). Releases are archived at Zenodo under the
concept DOI \href{https://doi.org/10.5281/zenodo.22983412}{10.5281/zenodo.22983412}, which always resolves
to the latest release. The repository also contains a separate small Lean project,
\texttt{formalization/cherry}, on a weighted family $\pi_\lambda$ (an extra weight $\lambda$ on every
matched edge, $\lambda=1$ being $\pi$); it is not needed for, and does not change, the theorem of this paper.
\begin{verbatim}
cd formalization && lake exe cache get && ./build.sh
lake env lean AxiomGuard.lean
lake build BGUnique            # uniqueness (a separate library)
cd ..                          # back to the repository root
certificates/verify.sh         # regenerate all certificates, compare
certificates/verify.sh --full  # also the certified search, n <= 491
\end{verbatim}
The plots in this paper are generated from the same data by \texttt{paper/figdata.py}, and the appendix
table by \texttt{paper/gen\_table.py}.

\section*{Acknowledgements}
The formalization, the certificate generators and much of the exploration were developed with extensive
assistance from Claude, an AI system made by Anthropic, working under the author's direction. The author
takes responsibility for the content. The correctness of the formal proof rests on the Lean kernel, not
on either.

\section*{Licensing}
Mathematics and Lean code: Apache-2.0. This paper: CC-BY-4.0. The vendored Telperion engine: Business
Source License~1.1, free for research, teaching and peer review.

\appendix
\clearpage
\section{The maximizers for $4\le n\le491$}\label{app:table}

Notation: $C^{c}$ is $c$ cherries at the centre, $A_j^{m}$ is $m$ arms with $j$ cherries, $L$ a leaf at
the centre. The third column is $\pi/\rho^{\,n-1}$, which by \cref{thm:growth} lies in
$[\tfrac{64}{621}\rho,\,2]$. At $n=21$, $C^{10}$ ties with the listed tree.
Generated from \texttt{BGSpiderTableData.lean} by \texttt{paper/gen\_table.py}.

{\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}rlr@{\quad}rlr@{\quad}rlr@{}}
\toprule
$n$ & maximizer & $\pi/\rho^{n-1}$ & $n$ & maximizer & $\pi/\rho^{n-1}$ & $n$ & maximizer & $\pi/\rho^{n-1}$\\
\midrule
\endhead
4 & $A_{1}$ & 1.3452 & 167 & $C^{3}$\,$A_{5}^{8}$\,$A_{4}^{8}$ & 1.1378 & 330 & $A_{5}^{25}$\,$A_{4}^{6}$ & 1.1288 \\
5 & $C^{2}$ & 1.3129 & 168 & $C^{3}$\,$A_{5}^{13}$\,$A_{4}^{2}$ & 1.1383 & 331 & $A_{5}^{30}$ & 1.1304 \\
6 & $C$\,$A_{1}$ & 1.2904 & 169 & $C^{3}$\,$A_{5}^{9}$\,$A_{4}^{7}$ & 1.1376 & 332 & $A_{5}^{26}$\,$A_{4}^{5}$ & 1.1291 \\
7 & $C^{3}$ & 1.3029 & 170 & $C^{4}$\,$A_{5}^{13}$\,$A_{4}^{2}$ & 1.1380 & 333 & $C$\,$A_{5}^{30}$ & 1.1283 \\
8 & $C^{2}$\,$A_{1}$ & 1.2657 & 171 & $C^{3}$\,$A_{5}^{10}$\,$A_{4}^{6}$ & 1.1373 & 334 & $A_{5}^{27}$\,$A_{4}^{4}$ & 1.1293 \\
9 & $C^{4}$ & 1.2929 & 172 & $C^{4}$\,$A_{5}^{14}$\,$A_{4}$ & 1.1378 & 335 & $A_{5}^{23}$\,$A_{4}^{9}$ & 1.1277 \\
10 & $C^{2}$\,$A_{2}$ & 1.2658 & 173 & $C^{3}$\,$A_{5}^{11}$\,$A_{4}^{5}$ & 1.1371 & 336 & $A_{5}^{28}$\,$A_{4}^{3}$ & 1.1296 \\
11 & $C^{5}$ & 1.2829 & 174 & $C^{4}$\,$A_{5}^{15}$ & 1.1375 & 337 & $A_{5}^{24}$\,$A_{4}^{8}$ & 1.1280 \\
12 & $C^{2}$\,$A_{3}$ & 1.2609 & 175 & $C^{3}$\,$A_{5}^{12}$\,$A_{4}^{4}$ & 1.1369 & 338 & $A_{5}^{29}$\,$A_{4}^{2}$ & 1.1299 \\
13 & $C^{6}$ & 1.2731 & 176 & $C^{5}$\,$A_{5}^{15}$ & 1.1365 & 339 & $A_{5}^{25}$\,$A_{4}^{7}$ & 1.1283 \\
14 & $C^{3}$\,$A_{3}$ & 1.2620 & 177 & $C^{3}$\,$A_{5}^{13}$\,$A_{4}^{3}$ & 1.1366 & 340 & $A_{5}^{30}$\,$A_{4}$ & 1.1302 \\
15 & $C^{7}$ & 1.2633 & 178 & $C^{2}$\,$A_{5}^{10}$\,$A_{4}^{7}$ & 1.1359 & 341 & $A_{5}^{26}$\,$A_{4}^{6}$ & 1.1286 \\
16 & $C^{3}$\,$A_{4}$ & 1.2587 & 179 & $C^{3}$\,$A_{5}^{14}$\,$A_{4}^{2}$ & 1.1364 & 342 & $A_{5}^{31}$ & 1.1304 \\
17 & $C^{8}$ & 1.2536 & 180 & $C^{2}$\,$A_{5}^{11}$\,$A_{4}^{6}$ & 1.1357 & 343 & $A_{5}^{27}$\,$A_{4}^{5}$ & 1.1289 \\
18 & $C^{4}$\,$A_{4}$ & 1.2575 & 181 & $C^{3}$\,$A_{5}^{15}$\,$A_{4}$ & 1.1361 & 344 & $A_{6}$\,$A_{5}^{30}$ & 1.1281 \\
19 & $C^{9}$ & 1.2440 & 182 & $C^{2}$\,$A_{5}^{12}$\,$A_{4}^{5}$ & 1.1354 & 345 & $A_{5}^{28}$\,$A_{4}^{4}$ & 1.1292 \\
20 & $C^{4}$\,$A_{5}$ & 1.2535 & 183 & $C^{3}$\,$A_{5}^{16}$ & 1.1359 & 346 & $A_{5}^{24}$\,$A_{4}^{9}$ & 1.1275 \\
21 & $C^{3}$\,$A_{3}^{2}$ & 1.2344 & 184 & $C^{3}$\,$A_{5}^{12}$\,$A_{4}^{5}$ & 1.1352 & 347 & $A_{5}^{29}$\,$A_{4}^{3}$ & 1.1295 \\
22 & $C^{5}$\,$A_{5}$ & 1.2504 & 185 & $C^{4}$\,$A_{5}^{16}$ & 1.1355 & 348 & $A_{5}^{25}$\,$A_{4}^{8}$ & 1.1278 \\
23 & $C^{4}$\,$A_{3}^{2}$ & 1.2335 & 186 & $C^{3}$\,$A_{5}^{13}$\,$A_{4}^{4}$ & 1.1350 & 349 & $A_{5}^{30}$\,$A_{4}^{2}$ & 1.1298 \\
24 & $C^{5}$\,$A_{6}$ & 1.2454 & 187 & $C^{2}$\,$A_{5}^{10}$\,$A_{4}^{8}$ & 1.1346 & 350 & $A_{5}^{26}$\,$A_{4}^{7}$ & 1.1281 \\
25 & $C^{4}$\,$A_{4}$\,$A_{3}$ & 1.2336 & 188 & $C^{3}$\,$A_{5}^{14}$\,$A_{4}^{3}$ & 1.1349 & 351 & $A_{5}^{31}$\,$A_{4}$ & 1.1301 \\
26 & $C^{6}$\,$A_{6}$ & 1.2409 & 189 & $C^{2}$\,$A_{5}^{11}$\,$A_{4}^{7}$ & 1.1344 & 352 & $A_{5}^{27}$\,$A_{4}^{6}$ & 1.1285 \\
27 & $C^{4}$\,$A_{4}^{2}$ & 1.2336 & 190 & $C^{3}$\,$A_{5}^{15}$\,$A_{4}^{2}$ & 1.1347 & 353 & $A_{5}^{32}$ & 1.1304 \\
28 & $C^{6}$\,$A_{7}$ & 1.2351 & 191 & $C^{2}$\,$A_{5}^{12}$\,$A_{4}^{6}$ & 1.1342 & 354 & $A_{5}^{28}$\,$A_{4}^{5}$ & 1.1288 \\
29 & $C^{5}$\,$A_{4}^{2}$ & 1.2322 & 192 & $C^{3}$\,$A_{5}^{16}$\,$A_{4}$ & 1.1345 & 355 & $A_{6}$\,$A_{5}^{31}$ & 1.1281 \\
30 & $C^{7}$\,$A_{7}$ & 1.2296 & 193 & $C^{2}$\,$A_{5}^{13}$\,$A_{4}^{5}$ & 1.1340 & 356 & $A_{5}^{29}$\,$A_{4}^{4}$ & 1.1291 \\
31 & $C^{5}$\,$A_{5}$\,$A_{4}$ & 1.2297 & 194 & $C^{3}$\,$A_{5}^{17}$ & 1.1343 & 357 & $A_{5}^{25}$\,$A_{4}^{9}$ & 1.1272 \\
32 & $C^{7}$\,$A_{8}$ & 1.2232 & 195 & $C^{2}$\,$A_{5}^{14}$\,$A_{4}^{4}$ & 1.1339 & 358 & $A_{5}^{30}$\,$A_{4}^{3}$ & 1.1294 \\
33 & $C^{5}$\,$A_{5}^{2}$ & 1.2271 & 196 & $C^{4}$\,$A_{5}^{17}$ & 1.1336 & 359 & $A_{5}^{26}$\,$A_{4}^{8}$ & 1.1276 \\
34 & $C^{8}$\,$A_{8}$ & 1.2171 & 197 & $C^{2}$\,$A_{5}^{15}$\,$A_{4}^{3}$ & 1.1337 & 360 & $A_{5}^{31}$\,$A_{4}^{2}$ & 1.1298 \\
35 & $C^{6}$\,$A_{5}^{2}$ & 1.2246 & 198 & $C$\,$A_{5}^{12}$\,$A_{4}^{7}$ & 1.1332 & 361 & $A_{5}^{27}$\,$A_{4}^{7}$ & 1.1280 \\
36 & $C^{4}$\,$A_{4}^{3}$ & 1.2162 & 199 & $C^{2}$\,$A_{5}^{16}$\,$A_{4}^{2}$ & 1.1335 & 362 & $A_{5}^{32}$\,$A_{4}$ & 1.1301 \\
37 & $C^{7}$\,$A_{5}^{2}$ & 1.2206 & 200 & $C^{2}$\,$A_{5}^{12}$\,$A_{4}^{7}$ & 1.1330 & 363 & $A_{5}^{28}$\,$A_{4}^{6}$ & 1.1283 \\
38 & $C^{5}$\,$A_{4}^{3}$ & 1.2159 & 201 & $C^{2}$\,$A_{5}^{17}$\,$A_{4}$ & 1.1333 & 364 & $A_{5}^{33}$ & 1.1304 \\
39 & $C^{7}$\,$A_{6}$\,$A_{5}$ & 1.2167 & 202 & $C^{2}$\,$A_{5}^{13}$\,$A_{4}^{6}$ & 1.1329 & 365 & $A_{5}^{29}$\,$A_{4}^{5}$ & 1.1287 \\
40 & $C^{5}$\,$A_{5}$\,$A_{4}^{2}$ & 1.2138 & 203 & $C^{2}$\,$A_{5}^{18}$ & 1.1331 & 366 & $A_{6}$\,$A_{5}^{32}$ & 1.1281 \\
41 & $C^{7}$\,$A_{6}^{2}$ & 1.2128 & 204 & $C^{2}$\,$A_{5}^{14}$\,$A_{4}^{5}$ & 1.1328 & 367 & $A_{5}^{30}$\,$A_{4}^{4}$ & 1.1290 \\
42 & $C^{6}$\,$A_{5}$\,$A_{4}^{2}$ & 1.2118 & 205 & $C^{3}$\,$A_{5}^{18}$ & 1.1329 & 368 & $A_{5}^{26}$\,$A_{4}^{9}$ & 1.1270 \\
43 & $C^{8}$\,$A_{6}^{2}$ & 1.2082 & 206 & $C^{2}$\,$A_{5}^{15}$\,$A_{4}^{4}$ & 1.1327 & 369 & $A_{5}^{31}$\,$A_{4}^{3}$ & 1.1294 \\
44 & $C^{6}$\,$A_{5}^{2}$\,$A_{4}$ & 1.2102 & 207 & $C$\,$A_{5}^{12}$\,$A_{4}^{8}$ & 1.1324 & 370 & $A_{5}^{27}$\,$A_{4}^{8}$ & 1.1274 \\
45 & $C^{8}$\,$A_{7}$\,$A_{6}$ & 1.2031 & 208 & $C^{2}$\,$A_{5}^{16}$\,$A_{4}^{3}$ & 1.1325 & 371 & $A_{5}^{32}$\,$A_{4}^{2}$ & 1.1297 \\
46 & $C^{6}$\,$A_{5}^{3}$ & 1.2085 & 209 & $C$\,$A_{5}^{13}$\,$A_{4}^{7}$ & 1.1323 & 372 & $A_{5}^{28}$\,$A_{4}^{7}$ & 1.1278 \\
47 & $C^{5}$\,$A_{4}^{4}$ & 1.2030 & 210 & $C^{2}$\,$A_{5}^{17}$\,$A_{4}^{2}$ & 1.1324 & 373 & $A_{5}^{33}$\,$A_{4}$ & 1.1301 \\
48 & $C^{7}$\,$A_{5}^{3}$ & 1.2056 & 211 & $C$\,$A_{5}^{14}$\,$A_{4}^{6}$ & 1.1321 & 374 & $A_{5}^{29}$\,$A_{4}^{6}$ & 1.1282 \\
49 & $C^{5}$\,$A_{5}$\,$A_{4}^{3}$ & 1.2013 & 212 & $C^{2}$\,$A_{5}^{18}$\,$A_{4}$ & 1.1323 & 375 & $A_{5}^{34}$ & 1.1304 \\
50 & $C^{7}$\,$A_{6}$\,$A_{5}^{2}$ & 1.2020 & 213 & $C$\,$A_{5}^{15}$\,$A_{4}^{5}$ & 1.1320 & 376 & $A_{5}^{30}$\,$A_{4}^{5}$ & 1.1286 \\
51 & $C^{6}$\,$A_{5}$\,$A_{4}^{3}$ & 1.1998 & 214 & $C^{2}$\,$A_{5}^{19}$ & 1.1322 & 377 & $A_{6}$\,$A_{5}^{33}$ & 1.1282 \\
52 & $C^{7}$\,$A_{6}^{2}$\,$A_{5}$ & 1.1983 & 215 & $C$\,$A_{5}^{16}$\,$A_{4}^{4}$ & 1.1319 & 378 & $A_{5}^{31}$\,$A_{4}^{4}$ & 1.1289 \\
53 & $C^{6}$\,$A_{5}^{2}$\,$A_{4}^{2}$ & 1.1984 & 216 & $C^{3}$\,$A_{5}^{19}$ & 1.1316 & 379 & $A_{5}^{27}$\,$A_{4}^{9}$ & 1.1268 \\
54 & $C^{7}$\,$A_{6}^{3}$ & 1.1947 & 217 & $C$\,$A_{5}^{17}$\,$A_{4}^{3}$ & 1.1317 & 380 & $A_{5}^{32}$\,$A_{4}^{3}$ & 1.1293 \\
55 & $C^{6}$\,$A_{5}^{3}$\,$A_{4}$ & 1.1970 & 218 & $C$\,$A_{5}^{13}$\,$A_{4}^{8}$ & 1.1315 & 381 & $A_{5}^{28}$\,$A_{4}^{8}$ & 1.1272 \\
56 & $C^{5}$\,$A_{4}^{5}$ & 1.1924 & 219 & $C$\,$A_{5}^{18}$\,$A_{4}^{2}$ & 1.1316 & 382 & $A_{5}^{33}$\,$A_{4}^{2}$ & 1.1297 \\
57 & $C^{6}$\,$A_{5}^{4}$ & 1.1956 & 220 & $C$\,$A_{5}^{14}$\,$A_{4}^{7}$ & 1.1314 & 383 & $A_{5}^{29}$\,$A_{4}^{7}$ & 1.1276 \\
58 & $C^{5}$\,$A_{5}$\,$A_{4}^{4}$ & 1.1910 & 221 & $C$\,$A_{5}^{19}$\,$A_{4}$ & 1.1315 & 384 & $A_{5}^{34}$\,$A_{4}$ & 1.1301 \\
59 & $C^{7}$\,$A_{5}^{4}$ & 1.1934 & 222 & $C$\,$A_{5}^{15}$\,$A_{4}^{6}$ & 1.1314 & 385 & $A_{5}^{30}$\,$A_{4}^{6}$ & 1.1280 \\
60 & $C^{6}$\,$A_{5}$\,$A_{4}^{4}$ & 1.1897 & 223 & $C^{2}$\,$A_{5}^{19}$\,$A_{4}$ & 1.1314 & 386 & $A_{5}^{35}$ & 1.1304 \\
61 & $C^{8}$\,$A_{5}^{4}$ & 1.1900 & 224 & $C$\,$A_{5}^{16}$\,$A_{4}^{5}$ & 1.1313 & 387 & $A_{5}^{31}$\,$A_{4}^{5}$ & 1.1284 \\
62 & $C^{6}$\,$A_{5}^{2}$\,$A_{4}^{3}$ & 1.1885 & 225 & $C^{2}$\,$A_{5}^{20}$ & 1.1313 & 388 & $A_{6}$\,$A_{5}^{34}$ & 1.1282 \\
63 & $C^{8}$\,$A_{6}$\,$A_{5}^{3}$ & 1.1867 & 226 & $C$\,$A_{5}^{17}$\,$A_{4}^{4}$ & 1.1312 & 389 & $A_{5}^{32}$\,$A_{4}^{4}$ & 1.1288 \\
64 & $C^{6}$\,$A_{5}^{3}$\,$A_{4}^{2}$ & 1.1873 & 227 & $A_{5}^{14}$\,$A_{4}^{8}$ & 1.1311 & 390 & $A_{5}^{28}$\,$A_{4}^{9}$ & 1.1267 \\
65 & $C^{5}$\,$A_{4}^{6}$ & 1.1835 & 228 & $C$\,$A_{5}^{18}$\,$A_{4}^{3}$ & 1.1311 & 391 & $A_{5}^{33}$\,$A_{4}^{3}$ & 1.1292 \\
66 & $C^{6}$\,$A_{5}^{4}$\,$A_{4}$ & 1.1862 & 229 & $A_{5}^{15}$\,$A_{4}^{7}$ & 1.1310 & 392 & $A_{5}^{29}$\,$A_{4}^{8}$ & 1.1271 \\
67 & $C^{5}$\,$A_{5}$\,$A_{4}^{5}$ & 1.1824 & 230 & $C$\,$A_{5}^{19}$\,$A_{4}^{2}$ & 1.1311 & 393 & $A_{5}^{34}$\,$A_{4}^{2}$ & 1.1296 \\
68 & $C^{6}$\,$A_{5}^{5}$ & 1.1850 & 231 & $A_{5}^{16}$\,$A_{4}^{6}$ & 1.1309 & 394 & $A_{5}^{30}$\,$A_{4}^{7}$ & 1.1275 \\
69 & $C^{5}$\,$A_{5}^{2}$\,$A_{4}^{4}$ & 1.1812 & 232 & $C$\,$A_{5}^{20}$\,$A_{4}$ & 1.1310 & 395 & $A_{5}^{35}$\,$A_{4}$ & 1.1300 \\
70 & $C^{7}$\,$A_{5}^{5}$ & 1.1832 & 233 & $A_{5}^{17}$\,$A_{4}^{5}$ & 1.1309 & 396 & $A_{5}^{31}$\,$A_{4}^{6}$ & 1.1279 \\
71 & $C^{6}$\,$A_{5}^{2}$\,$A_{4}^{4}$ & 1.1801 & 234 & $C$\,$A_{5}^{21}$ & 1.1309 & 397 & $A_{5}^{36}$ & 1.1304 \\
72 & $C^{8}$\,$A_{5}^{5}$ & 1.1802 & 235 & $A_{5}^{18}$\,$A_{4}^{4}$ & 1.1308 & 398 & $A_{5}^{32}$\,$A_{4}^{5}$ & 1.1283 \\
73 & $C^{6}$\,$A_{5}^{3}$\,$A_{4}^{3}$ & 1.1791 & 236 & $A_{5}^{14}$\,$A_{4}^{9}$ & 1.1307 & 399 & $A_{6}$\,$A_{5}^{35}$ & 1.1282 \\
74 & $C^{8}$\,$A_{6}$\,$A_{5}^{4}$ & 1.1771 & 237 & $A_{5}^{19}$\,$A_{4}^{3}$ & 1.1307 & 400 & $A_{5}^{33}$\,$A_{4}^{4}$ & 1.1288 \\
75 & $C^{6}$\,$A_{5}^{4}$\,$A_{4}^{2}$ & 1.1782 & 238 & $A_{5}^{15}$\,$A_{4}^{8}$ & 1.1307 & 401 & $A_{5}^{29}$\,$A_{4}^{9}$ & 1.1265 \\
76 & $C^{5}$\,$A_{5}$\,$A_{4}^{6}$ & 1.1750 & 239 & $A_{5}^{20}$\,$A_{4}^{2}$ & 1.1306 & 402 & $A_{5}^{34}$\,$A_{4}^{3}$ & 1.1292 \\
77 & $C^{6}$\,$A_{5}^{5}$\,$A_{4}$ & 1.1772 & 240 & $A_{5}^{16}$\,$A_{4}^{7}$ & 1.1306 & 403 & $A_{5}^{30}$\,$A_{4}^{8}$ & 1.1269 \\
78 & $C^{5}$\,$A_{5}^{2}$\,$A_{4}^{5}$ & 1.1740 & 241 & $C$\,$A_{5}^{20}$\,$A_{4}^{2}$ & 1.1306 & 404 & $A_{5}^{35}$\,$A_{4}^{2}$ & 1.1296 \\
79 & $C^{6}$\,$A_{5}^{6}$ & 1.1762 & 242 & $A_{5}^{17}$\,$A_{4}^{6}$ & 1.1306 & 405 & $A_{5}^{31}$\,$A_{4}^{7}$ & 1.1274 \\
80 & $C^{5}$\,$A_{5}^{3}$\,$A_{4}^{4}$ & 1.1730 & 243 & $C$\,$A_{5}^{21}$\,$A_{4}$ & 1.1305 & 406 & $A_{5}^{36}$\,$A_{4}$ & 1.1300 \\
81 & $C^{7}$\,$A_{5}^{6}$ & 1.1746 & 244 & $A_{5}^{18}$\,$A_{4}^{5}$ & 1.1306 & 407 & $A_{5}^{32}$\,$A_{4}^{6}$ & 1.1278 \\
82 & $C^{5}$\,$A_{5}^{4}$\,$A_{4}^{3}$ & 1.1720 & 245 & $C$\,$A_{5}^{22}$ & 1.1305 & 408 & $A_{5}^{37}$ & 1.1304 \\
83 & $C^{8}$\,$A_{5}^{6}$ & 1.1718 & 246 & $A_{5}^{19}$\,$A_{4}^{4}$ & 1.1306 & 409 & $A_{5}^{33}$\,$A_{4}^{5}$ & 1.1282 \\
84 & $C^{6}$\,$A_{5}^{4}$\,$A_{4}^{3}$ & 1.1712 & 247 & $A_{5}^{15}$\,$A_{4}^{9}$ & 1.1302 & 410 & $A_{6}$\,$A_{5}^{36}$ & 1.1282 \\
85 & $C^{8}$\,$A_{6}$\,$A_{5}^{5}$ & 1.1688 & 248 & $A_{5}^{20}$\,$A_{4}^{3}$ & 1.1305 & 411 & $A_{5}^{34}$\,$A_{4}^{4}$ & 1.1287 \\
86 & $C^{6}$\,$A_{5}^{5}$\,$A_{4}^{2}$ & 1.1704 & 249 & $A_{5}^{16}$\,$A_{4}^{8}$ & 1.1303 & 412 & $A_{5}^{30}$\,$A_{4}^{9}$ & 1.1263 \\
87 & $C^{5}$\,$A_{5}^{2}$\,$A_{4}^{6}$ & 1.1678 & 250 & $A_{5}^{21}$\,$A_{4}^{2}$ & 1.1305 & 413 & $A_{5}^{35}$\,$A_{4}^{3}$ & 1.1291 \\
88 & $C^{6}$\,$A_{5}^{6}$\,$A_{4}$ & 1.1696 & 251 & $A_{5}^{17}$\,$A_{4}^{7}$ & 1.1303 & 414 & $A_{5}^{31}$\,$A_{4}^{8}$ & 1.1268 \\
89 & $C^{5}$\,$A_{5}^{3}$\,$A_{4}^{5}$ & 1.1669 & 252 & $A_{5}^{22}$\,$A_{4}$ & 1.1305 & 415 & $A_{5}^{36}$\,$A_{4}^{2}$ & 1.1296 \\
90 & $C^{6}$\,$A_{5}^{7}$ & 1.1688 & 253 & $A_{5}^{18}$\,$A_{4}^{6}$ & 1.1303 & 416 & $A_{5}^{32}$\,$A_{4}^{7}$ & 1.1272 \\
91 & $C^{5}$\,$A_{5}^{4}$\,$A_{4}^{4}$ & 1.1661 & 254 & $A_{5}^{23}$ & 1.1304 & 417 & $A_{5}^{37}$\,$A_{4}$ & 1.1300 \\
92 & $C^{7}$\,$A_{5}^{7}$ & 1.1672 & 255 & $A_{5}^{19}$\,$A_{4}^{5}$ & 1.1303 & 418 & $A_{5}^{33}$\,$A_{4}^{6}$ & 1.1277 \\
93 & $C^{5}$\,$A_{5}^{5}$\,$A_{4}^{3}$ & 1.1653 & 256 & $C$\,$A_{5}^{23}$ & 1.1301 & 419 & $A_{5}^{38}$ & 1.1304 \\
94 & $C^{8}$\,$A_{5}^{7}$ & 1.1646 & 257 & $A_{5}^{20}$\,$A_{4}^{4}$ & 1.1304 & 420 & $A_{5}^{34}$\,$A_{4}^{5}$ & 1.1282 \\
95 & $C^{5}$\,$A_{5}^{6}$\,$A_{4}^{2}$ & 1.1645 & 258 & $A_{5}^{16}$\,$A_{4}^{9}$ & 1.1298 & 421 & $A_{6}$\,$A_{5}^{37}$ & 1.1282 \\
96 & $C^{5}$\,$A_{5}^{2}$\,$A_{4}^{7}$ & 1.1623 & 259 & $A_{5}^{21}$\,$A_{4}^{3}$ & 1.1304 & 422 & $A_{5}^{35}$\,$A_{4}^{4}$ & 1.1286 \\
97 & $C^{6}$\,$A_{5}^{6}$\,$A_{4}^{2}$ & 1.1637 & 260 & $A_{5}^{17}$\,$A_{4}^{8}$ & 1.1299 & 423 & $A_{5}^{31}$\,$A_{4}^{9}$ & 1.1262 \\
98 & $C^{5}$\,$A_{5}^{3}$\,$A_{4}^{6}$ & 1.1616 & 261 & $A_{5}^{22}$\,$A_{4}^{2}$ & 1.1304 & 424 & $A_{5}^{36}$\,$A_{4}^{3}$ & 1.1291 \\
99 & $C^{6}$\,$A_{5}^{7}$\,$A_{4}$ & 1.1631 & 262 & $A_{5}^{18}$\,$A_{4}^{7}$ & 1.1300 & 425 & $A_{5}^{32}$\,$A_{4}^{8}$ & 1.1266 \\
100 & $C^{5}$\,$A_{5}^{4}$\,$A_{4}^{5}$ & 1.1609 & 263 & $A_{5}^{23}$\,$A_{4}$ & 1.1304 & 426 & $A_{5}^{37}$\,$A_{4}^{2}$ & 1.1295 \\
101 & $C^{6}$\,$A_{5}^{8}$ & 1.1624 & 264 & $A_{5}^{19}$\,$A_{4}^{6}$ & 1.1300 & 427 & $A_{5}^{33}$\,$A_{4}^{7}$ & 1.1271 \\
102 & $C^{5}$\,$A_{5}^{5}$\,$A_{4}^{4}$ & 1.1602 & 265 & $A_{5}^{24}$ & 1.1304 & 428 & $A_{5}^{38}$\,$A_{4}$ & 1.1300 \\
103 & $C^{7}$\,$A_{5}^{8}$ & 1.1608 & 266 & $A_{5}^{20}$\,$A_{4}^{5}$ & 1.1301 & 429 & $A_{5}^{34}$\,$A_{4}^{6}$ & 1.1276 \\
104 & $C^{5}$\,$A_{5}^{6}$\,$A_{4}^{3}$ & 1.1595 & 267 & $C$\,$A_{5}^{24}$ & 1.1298 & 430 & $A_{5}^{39}$ & 1.1304 \\
105 & $C^{8}$\,$A_{5}^{8}$ & 1.1582 & 268 & $A_{5}^{21}$\,$A_{4}^{4}$ & 1.1302 & 431 & $A_{5}^{35}$\,$A_{4}^{5}$ & 1.1281 \\
106 & $C^{5}$\,$A_{5}^{7}$\,$A_{4}^{2}$ & 1.1588 & 269 & $A_{5}^{17}$\,$A_{4}^{9}$ & 1.1295 & 432 & $A_{6}$\,$A_{5}^{38}$ & 1.1282 \\
107 & $C^{5}$\,$A_{5}^{3}$\,$A_{4}^{7}$ & 1.1568 & 270 & $A_{5}^{22}$\,$A_{4}^{3}$ & 1.1302 & 433 & $A_{5}^{36}$\,$A_{4}^{4}$ & 1.1285 \\
108 & $C^{5}$\,$A_{5}^{8}$\,$A_{4}$ & 1.1581 & 271 & $A_{5}^{18}$\,$A_{4}^{8}$ & 1.1296 & 434 & $A_{6}^{2}$\,$A_{5}^{37}$ & 1.1260 \\
109 & $C^{5}$\,$A_{5}^{4}$\,$A_{4}^{6}$ & 1.1562 & 272 & $A_{5}^{23}$\,$A_{4}^{2}$ & 1.1303 & 435 & $A_{5}^{37}$\,$A_{4}^{3}$ & 1.1290 \\
110 & $C^{5}$\,$A_{5}^{9}$ & 1.1574 & 273 & $A_{5}^{19}$\,$A_{4}^{7}$ & 1.1297 & 436 & $A_{5}^{33}$\,$A_{4}^{8}$ & 1.1265 \\
111 & $C^{5}$\,$A_{5}^{5}$\,$A_{4}^{5}$ & 1.1556 & 274 & $A_{5}^{24}$\,$A_{4}$ & 1.1304 & 437 & $A_{5}^{38}$\,$A_{4}^{2}$ & 1.1295 \\
112 & $C^{6}$\,$A_{5}^{9}$ & 1.1568 & 275 & $A_{5}^{20}$\,$A_{4}^{6}$ & 1.1298 & 438 & $A_{5}^{34}$\,$A_{4}^{7}$ & 1.1270 \\
113 & $C^{5}$\,$A_{5}^{6}$\,$A_{4}^{4}$ & 1.1551 & 276 & $A_{5}^{25}$ & 1.1304 & 439 & $A_{5}^{39}$\,$A_{4}$ & 1.1300 \\
114 & $C^{7}$\,$A_{5}^{9}$ & 1.1552 & 277 & $A_{5}^{21}$\,$A_{4}^{5}$ & 1.1299 & 440 & $A_{5}^{35}$\,$A_{4}^{6}$ & 1.1275 \\
115 & $C^{5}$\,$A_{5}^{7}$\,$A_{4}^{3}$ & 1.1545 & 278 & $C$\,$A_{5}^{25}$ & 1.1295 & 441 & $A_{5}^{40}$ & 1.1304 \\
116 & $C^{4}$\,$A_{5}^{4}$\,$A_{4}^{7}$ & 1.1527 & 279 & $A_{5}^{22}$\,$A_{4}^{4}$ & 1.1300 & 442 & $A_{5}^{36}$\,$A_{4}^{5}$ & 1.1280 \\
117 & $C^{5}$\,$A_{5}^{8}$\,$A_{4}^{2}$ & 1.1539 & 280 & $A_{5}^{18}$\,$A_{4}^{9}$ & 1.1291 & 443 & $A_{6}$\,$A_{5}^{39}$ & 1.1282 \\
118 & $C^{4}$\,$A_{5}^{5}$\,$A_{4}^{6}$ & 1.1521 & 281 & $A_{5}^{23}$\,$A_{4}^{3}$ & 1.1301 & 444 & $A_{5}^{37}$\,$A_{4}^{4}$ & 1.1285 \\
119 & $C^{5}$\,$A_{5}^{9}$\,$A_{4}$ & 1.1534 & 282 & $A_{5}^{19}$\,$A_{4}^{8}$ & 1.1293 & 445 & $A_{6}^{2}$\,$A_{5}^{38}$ & 1.1261 \\
120 & $C^{4}$\,$A_{5}^{6}$\,$A_{4}^{5}$ & 1.1515 & 283 & $A_{5}^{24}$\,$A_{4}^{2}$ & 1.1302 & 446 & $A_{5}^{38}$\,$A_{4}^{3}$ & 1.1290 \\
121 & $C^{5}$\,$A_{5}^{10}$ & 1.1528 & 284 & $A_{5}^{20}$\,$A_{4}^{7}$ & 1.1294 & 447 & $A_{5}^{34}$\,$A_{4}^{8}$ & 1.1264 \\
122 & $C^{5}$\,$A_{5}^{6}$\,$A_{4}^{5}$ & 1.1510 & 285 & $A_{5}^{25}$\,$A_{4}$ & 1.1303 & 448 & $A_{5}^{39}$\,$A_{4}^{2}$ & 1.1295 \\
123 & $C^{6}$\,$A_{5}^{10}$ & 1.1520 & 286 & $A_{5}^{21}$\,$A_{4}^{6}$ & 1.1296 & 449 & $A_{5}^{35}$\,$A_{4}^{7}$ & 1.1269 \\
124 & $C^{5}$\,$A_{5}^{7}$\,$A_{4}^{4}$ & 1.1506 & 287 & $A_{5}^{26}$ & 1.1304 & 450 & $A_{5}^{40}$\,$A_{4}$ & 1.1299 \\
125 & $C^{7}$\,$A_{5}^{10}$ & 1.1502 & 288 & $A_{5}^{22}$\,$A_{4}^{5}$ & 1.1297 & 451 & $A_{5}^{36}$\,$A_{4}^{6}$ & 1.1274 \\
126 & $C^{5}$\,$A_{5}^{8}$\,$A_{4}^{3}$ & 1.1501 & 289 & $C$\,$A_{5}^{26}$ & 1.1292 & 452 & $A_{5}^{41}$ & 1.1304 \\
127 & $C^{4}$\,$A_{5}^{5}$\,$A_{4}^{7}$ & 1.1487 & 290 & $A_{5}^{23}$\,$A_{4}^{4}$ & 1.1299 & 453 & $A_{5}^{37}$\,$A_{4}^{5}$ & 1.1279 \\
128 & $C^{5}$\,$A_{5}^{9}$\,$A_{4}^{2}$ & 1.1496 & 291 & $A_{5}^{19}$\,$A_{4}^{9}$ & 1.1288 & 454 & $A_{6}$\,$A_{5}^{40}$ & 1.1283 \\
129 & $C^{4}$\,$A_{5}^{6}$\,$A_{4}^{6}$ & 1.1482 & 292 & $A_{5}^{24}$\,$A_{4}^{3}$ & 1.1300 & 455 & $A_{5}^{38}$\,$A_{4}^{4}$ & 1.1284 \\
130 & $C^{5}$\,$A_{5}^{10}$\,$A_{4}$ & 1.1492 & 293 & $A_{5}^{20}$\,$A_{4}^{8}$ & 1.1290 & 456 & $A_{6}^{2}$\,$A_{5}^{39}$ & 1.1261 \\
131 & $C^{4}$\,$A_{5}^{7}$\,$A_{4}^{5}$ & 1.1477 & 294 & $A_{5}^{25}$\,$A_{4}^{2}$ & 1.1301 & 457 & $A_{5}^{39}$\,$A_{4}^{3}$ & 1.1289 \\
132 & $C^{5}$\,$A_{5}^{11}$ & 1.1487 & 295 & $A_{5}^{21}$\,$A_{4}^{7}$ & 1.1292 & 458 & $A_{5}^{35}$\,$A_{4}^{8}$ & 1.1263 \\
133 & $C^{4}$\,$A_{5}^{8}$\,$A_{4}^{4}$ & 1.1472 & 296 & $A_{5}^{26}$\,$A_{4}$ & 1.1303 & 459 & $A_{5}^{40}$\,$A_{4}^{2}$ & 1.1294 \\
134 & $C^{6}$\,$A_{5}^{11}$ & 1.1477 & 297 & $A_{5}^{22}$\,$A_{4}^{6}$ & 1.1293 & 460 & $A_{5}^{36}$\,$A_{4}^{7}$ & 1.1268 \\
135 & $C^{4}$\,$A_{5}^{9}$\,$A_{4}^{3}$ & 1.1468 & 298 & $A_{5}^{27}$ & 1.1304 & 461 & $A_{5}^{41}$\,$A_{4}$ & 1.1299 \\
136 & $C^{7}$\,$A_{5}^{11}$ & 1.1458 & 299 & $A_{5}^{23}$\,$A_{4}^{5}$ & 1.1295 & 462 & $A_{5}^{37}$\,$A_{4}^{6}$ & 1.1273 \\
137 & $C^{4}$\,$A_{5}^{10}$\,$A_{4}^{2}$ & 1.1463 & 300 & $C$\,$A_{5}^{27}$ & 1.1289 & 463 & $A_{5}^{42}$ & 1.1304 \\
138 & $C^{4}$\,$A_{5}^{6}$\,$A_{4}^{7}$ & 1.1451 & 301 & $A_{5}^{24}$\,$A_{4}^{4}$ & 1.1297 & 464 & $A_{5}^{38}$\,$A_{4}^{5}$ & 1.1278 \\
139 & $C^{5}$\,$A_{5}^{10}$\,$A_{4}^{2}$ & 1.1459 & 302 & $A_{5}^{20}$\,$A_{4}^{9}$ & 1.1285 & 465 & $A_{6}$\,$A_{5}^{41}$ & 1.1283 \\
140 & $C^{4}$\,$A_{5}^{7}$\,$A_{4}^{6}$ & 1.1447 & 303 & $A_{5}^{25}$\,$A_{4}^{3}$ & 1.1299 & 466 & $A_{5}^{39}$\,$A_{4}^{4}$ & 1.1283 \\
141 & $C^{5}$\,$A_{5}^{11}$\,$A_{4}$ & 1.1455 & 304 & $A_{5}^{21}$\,$A_{4}^{8}$ & 1.1287 & 467 & $A_{6}^{2}$\,$A_{5}^{40}$ & 1.1261 \\
142 & $C^{4}$\,$A_{5}^{8}$\,$A_{4}^{5}$ & 1.1444 & 305 & $A_{5}^{26}$\,$A_{4}^{2}$ & 1.1301 & 468 & $A_{5}^{40}$\,$A_{4}^{3}$ & 1.1289 \\
143 & $C^{5}$\,$A_{5}^{12}$ & 1.1451 & 306 & $A_{5}^{22}$\,$A_{4}^{7}$ & 1.1289 & 469 & $A_{5}^{36}$\,$A_{4}^{8}$ & 1.1261 \\
144 & $C^{4}$\,$A_{5}^{9}$\,$A_{4}^{4}$ & 1.1440 & 307 & $A_{5}^{27}$\,$A_{4}$ & 1.1303 & 470 & $A_{5}^{41}$\,$A_{4}^{2}$ & 1.1294 \\
145 & $C^{6}$\,$A_{5}^{12}$ & 1.1439 & 308 & $A_{5}^{23}$\,$A_{4}^{6}$ & 1.1291 & 471 & $A_{5}^{37}$\,$A_{4}^{7}$ & 1.1267 \\
146 & $C^{4}$\,$A_{5}^{10}$\,$A_{4}^{3}$ & 1.1436 & 309 & $A_{5}^{28}$ & 1.1304 & 472 & $A_{5}^{42}$\,$A_{4}$ & 1.1299 \\
147 & $C^{3}$\,$A_{5}^{7}$\,$A_{4}^{7}$ & 1.1424 & 310 & $A_{5}^{24}$\,$A_{4}^{5}$ & 1.1294 & 473 & $A_{5}^{38}$\,$A_{4}^{6}$ & 1.1272 \\
148 & $C^{4}$\,$A_{5}^{11}$\,$A_{4}^{2}$ & 1.1432 & 311 & $C$\,$A_{5}^{28}$ & 1.1287 & 474 & $A_{5}^{43}$ & 1.1304 \\
149 & $C^{3}$\,$A_{5}^{8}$\,$A_{4}^{6}$ & 1.1420 & 312 & $A_{5}^{25}$\,$A_{4}^{4}$ & 1.1296 & 475 & $A_{5}^{39}$\,$A_{4}^{5}$ & 1.1278 \\
150 & $C^{4}$\,$A_{5}^{12}$\,$A_{4}$ & 1.1428 & 313 & $A_{5}^{21}$\,$A_{4}^{9}$ & 1.1282 & 476 & $A_{6}$\,$A_{5}^{42}$ & 1.1283 \\
151 & $C^{4}$\,$A_{5}^{8}$\,$A_{4}^{6}$ & 1.1417 & 314 & $A_{5}^{26}$\,$A_{4}^{3}$ & 1.1298 & 477 & $A_{5}^{40}$\,$A_{4}^{4}$ & 1.1283 \\
152 & $C^{4}$\,$A_{5}^{13}$ & 1.1424 & 315 & $A_{5}^{22}$\,$A_{4}^{8}$ & 1.1285 & 478 & $A_{6}^{2}$\,$A_{5}^{41}$ & 1.1261 \\
153 & $C^{4}$\,$A_{5}^{9}$\,$A_{4}^{5}$ & 1.1414 & 316 & $A_{5}^{27}$\,$A_{4}^{2}$ & 1.1300 & 479 & $A_{5}^{41}$\,$A_{4}^{3}$ & 1.1288 \\
154 & $C^{5}$\,$A_{5}^{13}$ & 1.1419 & 317 & $A_{5}^{23}$\,$A_{4}^{7}$ & 1.1287 & 480 & $A_{5}^{37}$\,$A_{4}^{8}$ & 1.1260 \\
155 & $C^{4}$\,$A_{5}^{10}$\,$A_{4}^{4}$ & 1.1411 & 318 & $A_{5}^{28}$\,$A_{4}$ & 1.1302 & 481 & $A_{5}^{42}$\,$A_{4}^{2}$ & 1.1294 \\
156 & $C^{6}$\,$A_{5}^{13}$ & 1.1405 & 319 & $A_{5}^{24}$\,$A_{4}^{6}$ & 1.1290 & 482 & $A_{5}^{38}$\,$A_{4}^{7}$ & 1.1266 \\
157 & $C^{4}$\,$A_{5}^{11}$\,$A_{4}^{3}$ & 1.1408 & 320 & $A_{5}^{29}$ & 1.1304 & 483 & $A_{5}^{43}$\,$A_{4}$ & 1.1299 \\
158 & $C^{3}$\,$A_{5}^{8}$\,$A_{4}^{7}$ & 1.1399 & 321 & $A_{5}^{25}$\,$A_{4}^{5}$ & 1.1292 & 484 & $A_{5}^{39}$\,$A_{4}^{6}$ & 1.1271 \\
159 & $C^{4}$\,$A_{5}^{12}$\,$A_{4}^{2}$ & 1.1405 & 322 & $C$\,$A_{5}^{29}$ & 1.1285 & 485 & $A_{5}^{44}$ & 1.1304 \\
160 & $C^{3}$\,$A_{5}^{9}$\,$A_{4}^{6}$ & 1.1395 & 323 & $A_{5}^{26}$\,$A_{4}^{4}$ & 1.1294 & 486 & $A_{5}^{40}$\,$A_{4}^{5}$ & 1.1277 \\
161 & $C^{4}$\,$A_{5}^{13}$\,$A_{4}$ & 1.1401 & 324 & $A_{5}^{22}$\,$A_{4}^{9}$ & 1.1279 & 487 & $A_{6}$\,$A_{5}^{43}$ & 1.1283 \\
162 & $C^{3}$\,$A_{5}^{10}$\,$A_{4}^{5}$ & 1.1392 & 325 & $A_{5}^{27}$\,$A_{4}^{3}$ & 1.1297 & 488 & $A_{5}^{41}$\,$A_{4}^{4}$ & 1.1282 \\
163 & $C^{4}$\,$A_{5}^{14}$ & 1.1398 & 326 & $A_{5}^{23}$\,$A_{4}^{8}$ & 1.1282 & 489 & $A_{6}^{2}$\,$A_{5}^{42}$ & 1.1261 \\
164 & $C^{3}$\,$A_{5}^{11}$\,$A_{4}^{4}$ & 1.1389 & 327 & $A_{5}^{28}$\,$A_{4}^{2}$ & 1.1299 & 490 & $A_{5}^{42}$\,$A_{4}^{3}$ & 1.1288 \\
165 & $C^{5}$\,$A_{5}^{14}$ & 1.1391 & 328 & $A_{5}^{24}$\,$A_{4}^{7}$ & 1.1285 & 491 & $A_{5}^{38}$\,$A_{4}^{8}$ & 1.1259 \\
166 & $C^{3}$\,$A_{5}^{12}$\,$A_{4}^{3}$ & 1.1386 & 329 & $A_{5}^{29}$\,$A_{4}$ & 1.1302 & & & \\
\bottomrule
\end{longtable}

}

\end{document}